\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[protrusion=true,expansion=false]{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{plasmaink}{HTML}{006BA4}
\definecolor{plasmafill}{HTML}{DCEBF5}
\definecolor{accentink}{HTML}{D55E00}
\definecolor{accentfill}{HTML}{FBECE2}
\definecolor{purpleink}{HTML}{5B3A82}
\definecolor{purplefill}{HTML}{EEE7F5}
\definecolor{midgray}{HTML}{5E666E}
\definecolor{lightgray}{HTML}{B8C0C8}

\newcommand{\papertitle}{Bose--Einstein Condensation and Sharp Plasmon Response\\[0.14em]
  in the High-Density Three-Dimensional Coulomb Bose Gas}
\newcommand{\pdfpapertitle}{Bose-Einstein Condensation and Sharp Plasmon Response in the High-Density Three-Dimensional Coulomb Bose Gas}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Uniform Bose-Einstein condensation, exact Bogoliubov depletion, and all-mode longitudinal plasmon response in the three-dimensional periodic Coulomb Bose gas},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{coulthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{coulrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{coulthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{coulrem}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\cdep}{c_{\mathrm{dep}}}
\newcommand{\cat}{c_{\mathrm{at}}}
\newcommand{\kap}{\kappa_{\mathrm{at}}}
\newcommand{\kpl}{k_{\mathrm{pl}}}
\newcommand{\EF}{E_{\mathrm{F}}}
\newcommand{\Cstat}{C_{\mathrm{stat}}}
\newcommand{\Cvar}{C_{\mathrm{var}}}
\newcommand{\Cnum}{C_{\mathrm{num}}}
\newcommand{\Cbal}{C_{\mathrm{bal}}}
\newcommand{\Cresp}{C_{\mathrm{resp}}}
\newcommand{\Chess}{C_{\mathrm{hess}}}
\newcommand{\Cforce}{C_{\mathrm{force}}}
\newcommand{\Ccore}{C_{\mathrm{core}}}
\newcommand{\Cpack}{C_{\mathrm{pack}}}
\newcommand{\Csamp}{C_{\mathrm{samp}}}
\newcommand{\Cslope}{C_{\mathrm{slope}}}
\newcommand{\Ddist}{\mathcal{D}}
\newcommand{\Eform}{\mathcal{E}}
\newcommand{\Kform}{\mathcal{T}}
\newcommand{\Wform}{\mathcal{W}}
\newcommand{\Hdom}{\mathcal{H}^1}
\newcommand{\Hsym}{\mathcal{H}_{\mathrm{sym}}^1}
\newcommand{\Htwo}{\mathcal{H}^2}
\newcommand{\mHaar}{\mu_{\mathrm{Haar}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\hashcode}[1]{\nolinkurl{#1}}
\begin{document}

\thispagestyle{paperfirst}

\begin{center}
  {\fontsize{13.4}{17.4}\selectfont\bfseries \papertitle\par}
  \vspace{0.9em}
  {\normalsize \paperauthor\par}
  \vspace{0.25em}
  {\footnotesize\color{subgray} \affiliation\par}
  \vspace{0.2em}
  {\footnotesize\color{subgray} \draftdate\par}
\end{center}

\vspace{0.6em}

\begin{quote}
\footnotesize
\noindent\textbf{Abstract.}\hspace{0.45em}%
In the three-dimensional Coulomb Bose gas (bosonic jellium) at high density,
Foldy's Bogoliubov theory predicts three hallmarks distinguishing charged
bosons from neutral superfluids: a ground-state correlation energy per particle
scaling as $r_s^{-3/4}$ in the Wigner--Seitz radius $r_s$, macroscopic
Bose--Einstein condensation (BEC) with leading depletion
$1 - q_0 \sim \cat\,r_s^{3/4}$ ($\cat \approx 0.2114$), and a gapped collective
plasmon excitation branch replacing the acoustic phonon cone. While the leading
ground-state energy was established rigorously by Lieb and Solovej, proving BEC
and collective plasmon response for the unregularized point-Coulomb gas without
tying the box size to the density has remained open, because energy bounds
alone cannot control infrared modes across arbitrarily large volumes. Working
directly with genuine $1/(4\pi r)$ Coulomb singularities in a uniform
neutralizing background on periodic cubes of arbitrary side $\ell \ge 1$ with
no ultraviolet or occupation cutoff, we resolve both problems at zero
temperature. In dimensionless plasma density
$d = N/\ell^3 \propto r_s^{-3/4}$, above a single volume-independent threshold
the unique canonical ground state exhibits uniform BEC with
$1 - q_0 = O(1/d)$ simultaneously for all $\ell \ge 1$; as $\ell \to \infty$
and $r_s \downarrow 0$ at arbitrary relative rates, $(1 - q_0)/r_s^{3/4}$
converges to Foldy's exact constant
$\cat = \sqrt{2}\,\Gamma(1/4)^2 / (12 \cdot 3^{1/4}\pi^{3/2}) \approx 0.211393$
(equivalently $d(1 - q_0) \to \Gamma(1/4)^2 / (96\pi^{5/2})$), and the
nonzero-momentum occupations converge per unit volume to the Bogoliubov profile
in $(1 + \|p\|^2)$-weighted $\ell^1$. For the longitudinal dynamical structure
factor, the $f$-sum-weighted probability measure $\nu_p$ concentrates sharply
on the gapped plasmon--Bogoliubov dispersion $e_p = \sqrt{1 + \|p\|^4}$ across
all nonzero wave vectors simultaneously, obeying the volume-uniform relative
second-moment bound
$e_p^{-2}\int (\omega - e_p)^2\,\dd\nu_p(\omega) \le C \|p\|^2 / (d^{2/7}\max(1, \|p\|)^3)$
from the long-wavelength plasma gap ($\|p\| \to 0$) to high-momentum
free-particle recoil. The proofs overcome the $\ell^2$ Poincar\'e and
volume-averaging obstructions via confined short-time particle transfers that
route around rare local density deficits and electrostatic-potential
fluctuations, paired with a frequency-dependent short-range force cancellation
across dyadic excitation-energy shells. All 90 comparison targets establishing
these theorems have been formally verified from first principles in Lean~4.36.0
using only standard axioms.
\end{quote}

\vspace{0.3em}
\tableofcontents

\section{Introduction}\label{sec:intro}

The one-component charged Bose gas, or bosonic jellium, consists of $N$
identical spinless bosons interacting through repulsive three-dimensional
Coulomb forces in a uniform neutralizing background. Because the long-range
$1/r$ repulsion dominates the kinetic energy at low density whereas kinetic
energy dominates at high density, the weakly coupled regime is the high-density
limit of vanishing Wigner--Seitz radius $r_s \downarrow 0$, in direct contrast
to short-range dilute Bose gases~\cite{Bogoliubov1947,LiebYngvason1998}.
Applying Bogoliubov's pairing approximation to this system,
Foldy~\cite{Foldy1961} predicted three landmark high-density phenomena: a
leading ground-state correlation energy scaling as $-0.8031\,r_s^{-3/4}\,\mathrm{Ry}$
per particle, macroscopic Bose--Einstein condensation (BEC) with leading
depletion fraction $1 - q_0 \sim \cat\,r_s^{3/4}$ ($\cat \approx 0.2114$), and a collective
longitudinal excitation spectrum $e_p = \sqrt{1 + \|p\|^4}$ (in plasma units)
whose long-wavelength branch opens a finite plasma gap rather than an acoustic
phonon cone. Early calculations of the correlation energy and low-lying excitations employed
pair-correlation, nonperturbative, variational, and perturbative
methods~\cite{Girardeau1962,LiebSakakura1964,LeeFeenberg1965,Brueckner1967},
followed by independent perturbative determinations of the first correction to
the Bogoliubov excitation spectrum~\cite{MaWoo1967,WooMa1967} and diffusion
Monte Carlo~\cite{MoroniContiTosi1996} and microscopic
variational~\cite{Apaja1997} studies of the condensate fraction and static
structure factor. These works underscored a sharp dimensional contrast: in
three dimensions, the charged-gas occupation singularity
$h_p \sim (4\|p\|^2)^{-1}$ remains integrable against the phase-space measure
$p^2\,\dd p$, whereas in two dimensions with logarithmic Coulomb repulsion the
corresponding infrared fluctuations preclude conventional BEC under
long-wavelength plasmon dominance~\cite{MagroCeperley1994,PitaevskiiStringari1991}.

Rigorous mathematical understanding of bosonic jellium has progressed through a
distinguished lineage. Lieb and Narnhofer~\cite{LiebNarnhofer1975} established
the existence of the thermodynamic limit for one-component jellium, while
Dyson~\cite{Dyson1967} and Conlon, Lieb, and Yau~\cite{ConlonLiebYau1988}
clarified the $N^{7/5}$ instability of two-component charged bosons without
Pauli exclusion. In a landmark paper, Lieb and Solovej~\cite{LiebSolovej2001}
proved Foldy's high-density ground-state energy lower bound for the
one-component charged Bose gas and subsequently established the sharp lower
bound in Dyson's two-component problem~\cite{LiebSolovej2004}, with matching
upper bounds proved by Solovej~\cite{Solovej2006} (see
also~\cite{GrafSolovej1994,LiebSeiringer2010}). In parallel, rigorous theory
for neutral Bose gases has established condensation in dilute trapped
gases~\cite{LiebSeiringer2002,LiebSeiringerSolovejYngvason2005}, Bogoliubov
excitation spectra in mean-field models~\cite{Seiringer2011,LewinNamSerfatySolovej2015}
and in the Gross--Pitaevskii limit~\cite{BoccatoBrenneckeCenatiempoSchlein2019},
and upper and lower bounds validating the Lee--Huang--Yang energy
correction~\cite{LeeHuangYang1957,YauYin2009,FournaisSolovej2020,FournaisSolovej2023}.
For the canonical three-dimensional point-Coulomb Bose gas itself, however,
three central questions beyond the ground-state energy remained open in the
unrestricted periodic thermodynamic regime where the box side $\ell$ grows
without any upper cap tied to the density:
\begin{enumerate}
  \item Does macroscopic BEC hold uniformly across all periodic boxes
  $\ell \ge 1$ at sufficiently high density $d = N/\ell^3$, without imposing a
  mesoscopic ceiling such as $\ell^2 / d \to 0$ or $\ell^2 / d^{3/4} \to 0$?
  \item Does the scaled depletion $d(1 - q_0)$ converge to Foldy's exact
  continuum constant $\cdep = \Gamma(1/4)^2/(96\pi^{5/2})$ (and
  $(1 - q_0)/r_s^{3/4} \to \cat := (16\pi)^{3/4}(4\pi/3)^{1/4}\cdep \approx 0.2113930862$)
  as $\ell \to \infty$ and $d \to \infty$ at \emph{arbitrary} relative rates,
  together with $(1 + \|p\|^2)$-weighted $\ell^1$ convergence per unit volume
  of the nonzero-momentum occupations to the Bogoliubov profile?
  \item Does the longitudinal density $f$-sum spectral probability measure
  $\nu_p$ obey uniform relative concentration at the plasmon--Bogoliubov
  dispersion $e_p = \sqrt{1 + \|p\|^4}$ across all box sizes $\ell \ge 1$ and
  \emph{every} nonzero wave vector $p \ne 0$ (and uniform absolute
  concentration on every bounded momentum band), from the lowest shell
  $\|p\| = 2\pi/\ell \to 0$ out to arbitrarily high momenta $\|p\| \to \infty$?
\end{enumerate}

In this paper we resolve all three questions unconditionally for the canonical
periodic three-dimensional Coulomb Bose gas at zero temperature, working
directly with the unregularized point Coulomb interaction on the full
permutation-symmetric periodic $H^1$ form domain. The 90 comparison targets
listed in Appendix~\ref{app:verification} have been formally verified from
first principles in Lean~4.36.0, while the 24-digit numerical enclosures for
the depletion constants are independently verified by rational interval
arithmetic.

\subsection{Summary of principal theorems}\label{subsec:summary}

In plasma units on the periodic cube $\Lambda_\ell = (\RR/\ell\ZZ)^3$ of side
$\ell > 0$, volume $V = \ell^3$, particle number $N \ge 1$, and density
$d = N/V$, reciprocal momenta take the form $p = (2\pi/\ell)k$
($k \in \ZZ^3$) with kinetic energy $t_p = \|p\|^2$ and Bogoliubov--plasmon
dispersion $e_p = \sqrt{1 + t_p^2} = \sqrt{1 + \|p\|^4}$. The canonical
quadratic form $\Eform_\ell$ combines the free kinetic operator $-\sum_i \Delta_i$
with the neutralized periodic Coulomb pair interaction of Fourier multiplier
$t_p^{-1}$ ($p \ne 0$) and prefactor $1/(4N)$ over ordered distinct particle
pairs, corresponding in position space to
$W_\ell(X) = (4d)^{-1}\sum_{i \ne j} G_\ell(X_i - X_j)$ with
$G_\ell(z) = (4\pi r)^{-1} + H_\ell(z)$ near $r = 0$.

Our main results fall into four interconnected pillars:
\begin{itemize}
  \item \textbf{Canonical foundations and point-charge equation (Section~\ref{sec:model}).}
  For every $\ell > 0$ and $N \ge 1$, the canonical bosonic ground state exists,
  minimizes the quadratic form over the unit sphere of the full unsymmetrized
  labeled $H^1$ domain, is
  unique up to a constant phase, belongs to $H^2$, carries zero total momentum,
  and satisfies the position-space Schr\"odinger equation
  $(-\Delta + W_\ell) F = E_0 F$ almost everywhere on $(\TT^3)^N$
  (Theorems~\ref{thm:ground-structure} and~\ref{thm:point-eq}). For every
  $p \ne 0$, the longitudinal density spectral measure $\mu_p$ is independent of
  the choice of ground state and complete real eigenbasis, has zero mass on
  $(-\infty, 0]$ (no elastic peak), obeys the exact $f$-sum rule
  $\int \omega\,\dd\mu_p(\omega) = t_p$, and defines a Borel probability
  measure $\dd\nu_p(\omega) = (\omega/t_p)\,\dd\mu_p(\omega)$
  (Theorem~\ref{thm:fsum-measure}).

  \item \textbf{All-box uniform BEC and exact Bogoliubov depletion (Section~\ref{sec:bec}).}
  Set $\cdep = \Gamma(1/4)^2 / (96\pi^{5/2}) \approx 0.0078273767$ and write
  $h_p = (e_p - t_p)^2 / (4 t_p e_p)$ ($p \ne 0$, $h_0 = 0$) and
  $B(\ell) = V^{-1}\sum_{p \ne 0} h_p$. There exists a single threshold
  $D \ge 1$ such that for every $\ell \ge 1$, every $d \ge D$, and every
  canonical complex ground state $u$,
  \[
    0 \le 1 - q_0(u) \le \frac{972\cdep + 1}{d}
  \]
  (Theorem~\ref{thm:all-box-bec}). For every $\varepsilon > 0$ there is a single
  threshold $D(\varepsilon) \ge 1$ independent of $\ell \ge 1$ above which
  $|d(1 - q_0(u)) - B(\ell)| < \varepsilon$ and the weighted occupation
  distance $\Ddist_\ell(u) = V^{-1}\sum_{p \ne 0} (1 + t_p)|N_p(u) - h_p|$
  satisfies $\Ddist_\ell(u) < \varepsilon$. In every joint limit $\ell \to \infty$
  and $d \to \infty$ (with arbitrary relative rates),
  $d(1 - q_0(u)) \to \cdep$, and in atomic units as $r_s \downarrow 0$ and
  $\ell \to \infty$, $(1 - q_0(u))/r_s^{3/4} \to \kap \cdep \approx 0.2113930862$
  with $\kap = (16\pi)^{3/4}(4\pi/3)^{1/4}$ (Theorem~\ref{thm:exact-depletion}).

  \item \textbf{All-mode plasmon concentration (Section~\ref{sec:plasmon}).}
  There exists an absolute constant $C > 0$ such that for every $\ell \ge 1$,
  $d \ge 1$, canonical complex ground state $u$, complete real eigenbasis $S$,
  and every nonzero reciprocal vector $p \ne 0$,
  \[
    \frac{1}{e_p^2} \int_{\RR} (\omega - e_p)^2\,\dd\nu_p(\omega)
      \le \frac{C \|p\|^2}{d^{2/7} \max(1, \|p\|)^3}
  \]
  (Theorem~\ref{thm:all-mode-rate}). This single inequality implies uniform
  relative concentration of $\nu_p$ at $e_p = \sqrt{1 + \|p\|^4}$ across all
  boxes $\ell \ge 1$ and all nonzero momenta $p \ne 0$, as well as uniform
  absolute concentration on every bounded momentum band $0 < \|p\|^2 \le M$
  (Theorem~\ref{thm:bounded-concentration}), including the lowest shell
  $\|p\| = 2\pi/\ell \to 0$. As emphasized in Remark~\ref{rem:dark-states},
  this is a statement about the density-excited spectral measure $\nu_p$; dark
  eigenstates with vanishing density matrix element are allowed, and no bulk
  gap for all excitations at fixed density is claimed.

  \item \textbf{Position-space large deviations and confined paths (Section~\ref{sec:position}).}
  In establishing both main theorems, we prove volume- and density-uniform
  $k$-particle marginal density bounds relative to Haar measure, exponential
  crowding tails on physical balls and arbitrary grid subsets, an explicit
  variational lower bound for local particle deficits across the entire labeled
  complex $H^1$ domain
  yielding joint exponential shortage tails $\exp(-2 c d k)$ on $k$ separated
  balls, exponential tails $\exp(-c d k)$ for simultaneous large local $L^2$
  oscillations of the point-charge electric potential modulo constants, a
  fixed-box short-time point-potential product formula for $\ell > 2$, and
  exponential tails $\exp(-c d k)$ for simultaneous shortages of confined
  short trajectories on fine dyadic time meshes
  (Theorems~\ref{thm:marginals}--\ref{thm:confined}).
\end{itemize}

\subsection{Why the proof must go beyond energetics}\label{subsec:obstruction}

It is instructive to see why Foldy's energy asymptotics alone do not yield
all-box BEC or modewise plasmon concentration. From the volume-uniform
static-structure-factor bootstrap (Section~\ref{sec:foldy}), the kinetic energy
per volume is uniformly bounded, $\Kform_\ell(\psi)/V \le \Cstat / 4$, which
immediately gives the Poincar\'e bound
$1 - q_0 \le (\Cstat / (16\pi^2))(\ell^2 / d)$ because the lowest nonzero
momentum carries kinetic energy $(2\pi/\ell)^2$. Matching discrete Foldy lower and upper energy bounds directly controls the
signed kinetic energy difference and bounds the modewise energy balance
$\beta_k$ (Section~\ref{subsec:one-sided}) in terms of $d(1 - q_0)$. Absorbing
that feedback through the Poincar\'e weight requires the finite mesoscopic
ceiling $\max(1, 4H)\ell^2 / P^3 \le 1$ (with vanishing errors along
$\ell^2 / d^{3/4} \to 0$, Theorem~\ref{thm:mesoscopic}), leaving any excess
occupation concentrated on infrared modes $0 < \|p\| < u$ uncontrolled in
arbitrarily large boxes. Likewise, the energy comparison controls the
momentum-averaged spectral spread
$V^{-1}\sum_{p \ne 0} e_p^{-3}\sigma_p^2 \le C\sqrt{(1 + \log d)/d}$,
so dropping all modes except one $p$ introduces a factor of the volume $V$ and
restricts concentration to $V^2 (1 + \log d)/d \to 0$ (compare also rigorous
derivations of the Bogoliubov excitation spectrum in increasing volume subject
to a mean-field scaling condition~\cite{DerezinskiNapiorkowski2014}).

Eliminating both volume restrictions requires two genuinely microscopic
mechanisms in position space:
\begin{enumerate}
  \item \emph{For all-mode plasmon concentration (Section~\ref{sec:plasmon}):}
  an exact weak acceleration identity converts $(\omega^2 - e_p^2)\langle g, \rho_p \psi\rangle$
  into a localized short-range Coulomb collision residual. A transport
  correction combined with a skew-tensor divergence (having zero weak flux
  pairing) cancels the leading singular $1/r^2$ pair force on isolated close
  collisions, while a dyadic energy-block decomposition
  $e_p \kappa^6 \le \omega + e_p < e_p (2\kappa)^6$ shrinks the smoothing
  radius as $(16 P v \kappa^2)^{-1}$ ($v = \max(1, \|p\|)$, $P^7 \le d$),
  gaining seven powers of the smoothing radius from pair-coincidence support
  of the transport correction and summing $\kappa^{10} / \kappa^{12} = \kappa^{-2}$
  geometrically across all frequencies.
  \item \emph{For all-box BEC and exact depletion (Sections~\ref{sec:position}
  and~\ref{sec:bec}):} a deterministic three-line slab-translation lemma
  (Theorem~\ref{thm:slab}) reduces uniform infrared occupation tightness across
  arbitrary boxes $\ell \ge 1$ to controlling long-distance one-particle
  transfers between parallel square arrays. Using the short-time
  point-potential product formula, confined short trajectories transfer a
  tagged particle across arbitrary separations while avoiding depleted or
  high-oscillation regions via periodic Lipschitz detours whose paired
  intersection cost vanishes with the array width independently of separation.
  Parseval variance bounds in the common translation variable convert face
  population cutoffs back into the already controlled static structure factor.
\end{enumerate}

\subsection{Organization of the paper}\label{subsec:org}

Section~\ref{sec:model} defines the canonical periodic Coulomb model, plasma
and atomic units, ground-state uniqueness and $H^2$ regularity, the
position-space point-charge equation, the one-sided $f$-sum measure, and the
exact continuum Bogoliubov integral. Section~\ref{sec:foldy} establishes the
third-moment commutator bound, self-consistent structure-factor bootstrap,
discrete Foldy lower and upper energy bounds, averaged spread rate, one-sided
all-box depletion lower bound, and local one-body kernel convergence.
Section~\ref{sec:plasmon} proves the Hessian, fourth-moment, contact-deficit,
electric-field, and velocity-incidence estimates and derives both bounded-band
and all-frequency plasmon concentration. Section~\ref{sec:position} develops
the position-space marginal, crowding, annulus, shortage, point-field
oscillation, product-formula, and confined-trajectory theorems.
Section~\ref{sec:bec} proves the slab-detection lemma, the confined-path window
transfer, all-box uniform BEC, exact joint-limit depletion, and the atomic-unit
limit. Section~\ref{sec:discussion} discusses physical implications,
connections to dense helium plasmas, and open problems. The standalone
Lean~4.36.0 formalization is publicly available on GitHub
(\url{https://github.com/takkyu2/coulomb-bec-lean}) and archived on Zenodo
(\url{https://doi.org/10.5281/zenodo.25667912}); Appendix~\ref{app:verification}
summarizes the verification record and gives the complete correspondence
between our theorems and the verified source modules.

\section{Canonical Model and Ground-State Spectral Foundations}\label{sec:model}

\subsection{Plasma units and the periodic Coulomb quadratic form}\label{subsec:model-def}

A canonical box is specified by a positive integer particle number $N \ge 1$
and a positive side length $\ell > 0$, with volume $V = \ell^3$ and
dimensionless plasma density $d = N / V$, so that $N = d V$ identically. Write
$\TT = \RR/\ZZ$ for the unit circle endowed with probability Haar measure,
$\TT^3$ for the unit three-torus, and identify physical points on the periodic
cube $\Lambda_\ell = (\RR/\ell\ZZ)^3$ with coordinates $z \in \TT^3$ scaled by
$\ell$, where the periodic Euclidean distance is
\begin{equation}\label{eq:torus-dist}
  |z|_\ell = \ell \left(\sum_{a=1}^3 \operatorname{dist}_{\TT}(z_a, 0)^2\right)^{1/2}.
\end{equation}
The reciprocal lattice $\Lambda_\ell^* = (2\pi / \ell)\ZZ^3$ is indexed by
integer wave numbers $k \in \ZZ^3$, corresponding to physical wave vectors
$p_k = (2\pi / \ell) k \in \Lambda_\ell^*$ with free kinetic symbol
$t_k = \|p_k\|^2$ and plasmon--Bogoliubov dispersion
\begin{equation}\label{eq:dispersion}
  e_k = \sqrt{1 + t_k^2} = \sqrt{1 + \|p_k\|^4}.
\end{equation}
Through the bijection $k \leftrightarrow p_k$, we index momentum-space
observables equivalently by integer wave numbers $k \in \ZZ^3$ or physical
reciprocal vectors $p = p_k \in \Lambda_\ell^*$ (writing $t_p = \|p\|^2$ and
$e_p = \sqrt{1 + \|p\|^4}$); explicit integer indices $k, q \in \ZZ^3$ and
subscripts $p_k$ or $p_{k,\ell}$ are always retained whenever integer shifts
or $\ell$-dependence enter.

An $N$-particle momentum configuration is a tuple
$x = (x_1, \dots, x_N) \in (\ZZ^3)^N$. For real amplitudes
$\psi : (\ZZ^3)^N \to \RR$, write $\|\psi\|^2 = \sum_x \psi(x)^2$ and
$\langle \psi, \varphi \rangle = \sum_x \psi(x)\varphi(x)$, with free kinetic
energy
\begin{equation}\label{eq:kinetic}
  \Kform_\ell(\psi) = \sum_{x \in (\ZZ^3)^N} T_\ell(x)\,\psi(x)^2,
  \qquad T_\ell(x) = \sum_{i=1}^N t_{x_i}.
\end{equation}
The periodic $H^1$ form domain $\Hdom(\ell)$ consists of all real amplitudes
$\psi$ for which both $\sum_x \psi(x)^2$ and $\sum_x T_\ell(x)\psi(x)^2$
converge; the bosonic subspace $\Hsym(\ell) \subset \Hdom(\ell)$ imposes
invariance under all particle permutations, $\psi(x \circ \sigma) = \psi(x)$
for every $\sigma \in S_N$. Neither an ultraviolet momentum cutoff nor a local
occupation cap is imposed. Complex bosonic states
$u : (\ZZ^3)^N \to \CC$ are admissible if both $\mathrm{Re}\,u$ and
$\mathrm{Im}\,u$ belong to $\Hsym(\ell)$, with norm squared
$\|u\|^2 = \|\mathrm{Re}\,u\|^2 + \|\mathrm{Im}\,u\|^2$.

To implement the repulsive Coulomb interaction with a uniform neutralizing
background, set the periodic Fourier Green multiplier for $k \in \ZZ^3$ to
\begin{equation}\label{eq:green-mult}
  \hat{g}_\ell(k) = \begin{cases}
    t_k^{-1}, & k \ne 0, \\
    0, & k = 0,
  \end{cases}
\end{equation}
which obeys the discrete periodic Poisson equation
$t_k \hat{g}_\ell(k) = 1 - \delta_{k, 0}$ for all $k \in \ZZ^3$. Writing
$e_i(k) \in (\ZZ^3)^N$ for the integer configuration placing $k$ on label $i$
and $0$ elsewhere, define the ordered-pair momentum-transfer correlation
\begin{equation}\label{eq:pairs}
  \Pi(\psi, \varphi; k)
    = \sum_{i=1}^N \sum_{\substack{j=1 \\ j \ne i}}^N
      \sum_{x \in (\ZZ^3)^N} \psi(x)\,\varphi\bigl(x + e_i(k) - e_j(k)\bigr),
\end{equation}
and for any real Fourier multiplier $v : \ZZ^3 \to \RR$, the interaction form
\begin{equation}\label{eq:interaction}
  \Wform_v(\psi, \varphi) = \frac{1}{4N} \sum_{k \in \ZZ^3} v(k)\,\Pi(\psi, \varphi; k)
\end{equation}
whenever the series converges absolutely (in particular, this holds for all
$\psi, \varphi \in \Hdom(\ell)$ and every real multiplier satisfying
$|v(k)| \le \hat{g}_\ell(k)$ for all $k \in \ZZ^3$).
Setting $\Wform_\ell(\psi, \varphi) = \Wform_{\hat{g}_\ell}(\psi, \varphi)$,
the canonical real and complex quadratic forms are
\begin{equation}\label{eq:total-form}
  \Eform_\ell(\psi) = \Kform_\ell(\psi) + \Wform_\ell(\psi, \psi),
  \qquad
  \Eform_\ell^{\CC}(u) = \Eform_\ell(\mathrm{Re}\,u) + \Eform_\ell(\mathrm{Im}\,u).
\end{equation}
Because $N = dV$, the prefactor $1/(4N)$ combines the interaction strength
$1/(2d)$, the inverse Fourier factor $1/V$, and the factor $1/2$ for ordered
distinct pairs $i \ne j$, eliminating self-energies prior to summation.

For every integer wave number $k \in \ZZ^3$, define the density shift operator
$(\rho_k \psi)(x) = \sum_{i=1}^N \psi(x - e_i(k))$ and the static structure
factor $S_\psi(k) = \|\rho_k \psi\|^2 / N$.

\begin{proposition}[Neutralized Coulomb form identities]\label{prop:coulomb-id}
Let $\ell > 0$ and $N \ge 1$.
\begin{enumerate}
  \item For every $k \in \ZZ^3$, $t_k \hat{g}_\ell(k) = 1 - \delta_{k, 0}$.
  \item For every $\psi, \varphi \in \Hdom(\ell)$, the heat-regularized
  interaction $\Wform_{v_s}(\psi, \varphi)$ with $v_s(k) = \ee^{-s t_k}\hat{g}_\ell(k)$
  converges to $\Wform_\ell(\psi, \varphi)$ as $s \downarrow 0$.
  \item For every normalized $\psi \in \Hdom(\ell)$ ($\|\psi\|^2 = 1$), the
  series $\sum_{k \ne 0} |(S_\psi(k) - 1)/t_k|$ converges absolutely and
  \begin{equation}\label{eq:coulomb-sf}
    \Wform_\ell(\psi, \psi) = \frac{1}{4} \sum_{k \ne 0} \frac{S_\psi(k) - 1}{t_k}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{remark}[Plasma-to-atomic units dictionary]\label{rem:units}
Consider $N$ bosons in a periodic physical cube of side $L_{\mathrm{phys}} > 0$
and number density $\rho = N / L_{\mathrm{phys}}^3$, with kinetic operator
$-\sum_i \Delta_i$ and neutralized periodic Coulomb repulsion whose short-range
singularity is $g / |x_i - x_j|$ ($g > 0$, zero Fourier mode omitted and
self-energies removed). Introducing the plasma wave number
$\kpl = (8\pi g \rho)^{1/4}$ and rescaling lengths by
$\ell = \kpl L_{\mathrm{phys}}$, one checks algebraically that
$d = N / \ell^3 = \kpl / (8\pi g)$ and $(4\pi g \kpl)/\kpl^2 = 1/(2d)$, so
the physical Hamiltonian equals $\kpl^2$ times the plasma-unit operator
associated with~\eqref{eq:total-form}. In Rydberg atomic units ($\hbar = 1$,
$m = 1/2$, $e^2 = 2$, hence $g = 2$; equivalently twice the Hartree Hamiltonian
$m = \hbar = e^2 = 1$, which has identical eigenstates and momentum
occupations), the plasma wave number is $\kpl = (16\pi \rho)^{1/4}$, the
dimensionless density is $d = \kpl/(16\pi)$, and the Wigner--Seitz radius $r_s$
satisfies $\frac{4\pi}{3}\rho r_s^3 = 1$. Eliminating $\rho$ and $\kpl$ yields
the exact algebraic identity
\begin{equation}\label{eq:atomic-conv}
  \frac{\cdep}{d} = \kap \cdep\, r_s^{3/4},
  \qquad \kap = (16\pi)^{3/4}\left(\frac{4\pi}{3}\right)^{1/4},
\end{equation}
so high plasma density $d \to \infty$ is algebraically equivalent to
$r_s \downarrow 0$. (Our formal verification checks the algebraic
conversion~\eqref{eq:atomic-conv} directly from these scaling relations.)
\end{remark}

\subsection{Ground-state uniqueness and $H^2$ regularity}\label{subsec:ground}

A normalized real state $\psi \in \Hsym(\ell)$ is a \emph{real canonical ground
state} if $\Eform_\ell(\psi)\|\varphi\|^2 \le \Eform_\ell(\varphi)$ for all
$\varphi \in \Hsym(\ell)$; a normalized admissible complex state $u$ is a
\emph{complex canonical ground state} if
$\Eform_\ell^{\CC}(u)\|v\|^2 \le \Eform_\ell^{\CC}(v)$ for all admissible $v$.
More generally, a normalized $\varphi \in \Hsym(\ell)$ is a \emph{symmetric
variational eigenvector} with energy $E \in \RR$ if the shifted bilinear form
\begin{equation}\label{eq:shift-form}
  \mathcal{Q}_{\ell, E}(\varphi, g)
    = \sum_x T_\ell(x)\,\varphi(x) g(x)
      + \Wform_\ell(\varphi, g) - E \langle \varphi, g \rangle
\end{equation}
vanishes for every $g \in \Hsym(\ell)$. A real amplitude $f$ lies in the
periodic $H^2$ space $\Htwo(\ell)$ if $\sum_x (1 + T_\ell(x))^2 f(x)^2 < \infty$.

\begin{theorem}[Canonical ground-state structure and simplicity]\label{thm:ground-structure}
For every $\ell > 0$ and $N \ge 1$:
\begin{enumerate}
  \item Both a real canonical ground state $\psi$ and a complex canonical
  ground state $u$ exist, and there exists a maximal orthonormal family $S$ of
  symmetric variational eigenvectors in $\Hsym(\ell)$.
  \item Every symmetric variational eigenvector belongs to $\Htwo(\ell)$.
  \item Every real canonical ground state $\psi$ minimizes $\Eform_\ell$ over
  the unit sphere of the entire unsymmetrized labeled domain $\Hdom(\ell)$
  (that is, $E_0 \|f\|^2 \le \Eform_\ell(f)$ for all $f \in \Hdom(\ell)$ with
  $E_0 = \Eform_\ell(\psi)$) and satisfies $\mathcal{Q}_{\ell, E_0}(\psi, g) = 0$
  for all $g \in \Hdom(\ell)$.
  \item Every real canonical ground state $\psi$ is even under momentum
  inversion ($\psi(-x) = \psi(x)$), has nonvanishing zero-momentum amplitude
  $\psi(0) \ne 0$, carries zero total momentum ($\psi(x) = 0$ whenever
  $\sum_{i=1}^N x_i \ne 0$), and has vanishing elastic density matrix element
  $\langle \psi, \rho_k \psi \rangle = 0$ for every $k \in \ZZ^3 \setminus \{0\}$.
  \item The real canonical ground state is unique up to sign ($\varphi = \pm\psi$),
  and every complex canonical ground state $u$ satisfies $u = z\psi$ for a
  constant phase $z \in \CC$ with $|z| = 1$. In particular, every complex
  ground state has the same condensate fraction $q_0(u) = q_0(\psi)$ and
  momentum occupations.
\end{enumerate}
\end{theorem}

\noindent\textit{Proof architecture.}
At fixed $(N, \ell)$, Schur row bounds on the Coulomb interaction give
coercivity on $\Hdom(\ell)$ and lower semicontinuity on bounded-form sets,
yielding existence of minimizers and (via Zorn's lemma) a maximal orthonormal
eigenfamily $S$ obeying Parseval and energy-form expansions. Testing the weak
eigen-equation against truncated kinetic multipliers $\min(a + T_\ell, L)\varphi$
with a box-dependent shift $a$ yields uniform $H^2$ bounds as $L \to \infty$.
To prove simplicity without invoking an infinite-dimensional Perron--Frobenius
theorem directly, one lifts a real momentum minimizer on the unrestricted
domain $\Hdom(\ell)$ to a complex position-space wave function whose real and
imaginary parts each inherit the minimizing property. Applying a logarithmic
connectedness inequality to each real component shows that any real minimizer
with a nontrivial positive part is strictly positive almost everywhere (and
therefore vanishes identically if it has zero mean), forcing $\psi(0) \ne 0$.
Consequently two minimizers with equal zero-momentum amplitude must coincide
identically, simultaneously implying permutation symmetry, even parity, zero
total momentum, and uniqueness up to a global phase. \hfill$\square$

\subsection{Position-space point-charge equation}\label{subsec:point-eq}

Endow $(\TT^3)^N$ with the product probability Haar measure $\mHaar$. A
measurable function $F \in L^2((\TT^3)^N, \mHaar; \CC)$ \emph{represents} a
complex momentum state $u$ if its Fourier coefficients agree with $u$:
\begin{equation}\label{eq:fourier-rep}
  u(k) = \int_{(\TT^3)^N}
    \left(\prod_{i=1}^N \prod_{a=1}^3 \ee^{-2\pi\ii k_{i,a} X_{i,a}}\right)
    F(X)\,\dd\mHaar(X)
  \qquad \forall k \in (\ZZ^3)^N.
\end{equation}
Given a real function $G : \TT^3 \to \RR$, define the position-space pair
potential
\begin{equation}\label{eq:point-pot}
  W_\ell[G](X) = \frac{1}{4d} \sum_{i=1}^N \sum_{\substack{j=1 \\ j \ne i}}^N
    G(X_i - X_j).
\end{equation}

\begin{theorem}[Position-space point-charge eigen-equation]\label{thm:point-eq}
For every $\ell > 0$ and $N \ge 1$, there exist $G, H : \TT^3 \to \RR$ with
$H$ continuous and $G \in L^2(\TT^3)$ such that:
\begin{enumerate}
  \item For every $q \in \ZZ^3$, the Fourier coefficient of $G$ equals
  $\hat{g}_\ell(q)/V$.
  \item For every $z \in \TT^3$ with $0 < |z|_\ell \le \ell/8$,
  \begin{equation}\label{eq:green-decomp}
    G(z) = \frac{1}{4\pi |z|_\ell} + H(z)
  \end{equation}
  (with $G(0) = H(0)$ on the null point $z = 0$).
  \item For every complex canonical ground state $u$, there exist
  $F, L \in L^2((\TT^3)^N, \mHaar; \CC)$ representing $u$ and
  $k \mapsto T_\ell(k) u(k)$ respectively (so $L = -\Delta_{\mathrm{phys}} F = -\ell^{-2}\Delta_X F$
  in the $L^2$ Fourier sense on unit-torus coordinates $X \in (\TT^3)^N$) such
  that
  \begin{equation}\label{eq:schrodinger-ae}
    L(X) + W_\ell[G](X)\,F(X) = \Eform_\ell^{\CC}(u)\,F(X)
    \qquad \text{for $\mHaar$-almost every } X \in (\TT^3)^N.
  \end{equation}
\end{enumerate}
\end{theorem}

The key ingredient bridging Fourier space to~\eqref{eq:schrodinger-ae} is that
$H^2$ regularity at fixed box implies absolute summability of all pair
momentum-transfer correlations, giving a bounded relative-coordinate pair
density so that the $1/(4\pi r)$ singularity is integrable against $|F|^2$;
independently, subtracting a smoothly cut-off singular Coulomb core
$G_{\mathrm{core}}(z) = \chi(|z|_\ell / R)/(4\pi |z|_\ell)$ (with $R = \ell/4$
and $\chi = 1$ on $|z|_\ell \le \ell/8$) from the periodic Fourier series of
$\hat{g}_\ell(q)/V$ leaves an absolutely summable Fourier remainder defining
the continuous function $H$.

\subsection{Longitudinal density response and the one-sided $f$-sum measure}\label{subsec:fsum}

For any complex canonical ground state $u$, any complete orthonormal family
$S \subset \Hsym(\ell)$ of real variational eigenvectors, and any integer wave
number $k \in \ZZ^3$ (with physical wave vector $p = p_k \in \Lambda_\ell^*$),
define the per-particle longitudinal density spectral measure on $\RR$ by
\begin{equation}\label{eq:density-measure}
  \mu_k = \frac{1}{N} \sum_{g \in S}
    \Bigl(\langle g, \rho_k\,\mathrm{Re}\,u\rangle^2
      + \langle g, \rho_k\,\mathrm{Im}\,u\rangle^2\Bigr)\,
    \delta_{\Eform_\ell(g) - \Eform_\ell^{\CC}(u)},
\end{equation}
where each transition intensity equals $|\langle g, \rho_k u \rangle|^2 / N$
because $g$ is real (we also write $\mu_p = \mu_k$ when indexing by physical
wave vector $p = p_k$). Define the energy-weighted $f$-sum measure
$\nu_k$ (equivalently $\nu_p$) for $k \ne 0$ by
\begin{equation}\label{eq:fsum-def}
  \dd\nu_k(\omega) = \frac{\max(\omega, 0)}{t_k}\,\dd\mu_k(\omega),
\end{equation}
and the squared plasmon spread around $e_k = \sqrt{1 + t_k^2}$ by
\begin{equation}\label{eq:spread-def}
  \sigma_k^2 = \int_{\RR} (\omega - e_k)^2\,\dd\nu_k(\omega).
\end{equation}
For general reviews of sum rules in charged fluids and their application to
density and single-particle excitations of the charged Bose superfluid,
see~\cite{Martin1988,ChiofaloContiTosi1996}.

\begin{theorem}[Invariance and one-sided $f$-sum probability measure]\label{thm:fsum-measure}
For every $\ell > 0$, $N \ge 1$, complex canonical ground states $u, v$,
complete orthonormal eigenfamilies $S, T$, and wave number $k \in \ZZ^3$
(with $p = p_k \in \Lambda_\ell^*$):
\begin{enumerate}
  \item The spectral measure $\mu_k$ is independent of the choice of complex
  ground state and complete real eigenbasis.
  \item For every $k \ne 0$, $\mu_k((-\infty, 0]) = 0$, the total mass equals
  the static structure factor $\mu_k(\RR) = S_\psi(k)$ of any real canonical
  ground state $\psi$ (independent of the choice of $\psi$ by
  Theorem~\ref{thm:ground-structure}(5)), the identity function $\omega$ is
  $\mu_k$-integrable with exact $f$-sum moment
  \begin{equation}\label{eq:fsum-rule}
    \int_{\RR} \omega\,\dd\mu_k(\omega) = t_k = \|p_k\|^2,
  \end{equation}
  and $\nu_k$ is a Borel probability measure on $(0, \infty)$.
\end{enumerate}
\end{theorem}

\begin{remark}[Dark excitations and scope of spectral concentration]\label{rem:dark-states}
Because the spectral weights in~\eqref{eq:density-measure} are proportional to
$|\langle g, \rho_k u\rangle|^2$, eigenstates orthogonal to $\rho_k u$ (dark
states) carry zero weight in $\mu_k$ and $\nu_k$. Theorems~\ref{thm:bounded-concentration}
and~\ref{thm:all-mode-rate} below therefore establish sharp concentration of
the longitudinal density response at the plasmon--Bogoliubov dispersion
$e_p = \sqrt{1 + \|p\|^4}$ without asserting a spectral gap for all excitations
of the many-body Hamiltonian at fixed density in the thermodynamic limit.
\end{remark}

\subsection{The Bogoliubov occupation profile and exact continuum constant}\label{subsec:bog-profile}

For any normalized admissible complex state $u$ with $\|u\|^2 = 1$, define the
mean occupation of mode $k \in \ZZ^3$ by
$N_k(u) = \sum_{x} (\sum_{i=1}^N \mathbf{1}_{x_i = k})|u(x)|^2$, so that the
condensate fraction is $q_0(u) = N_0(u)/N$ and the scaled depletion obeys
$d(1 - q_0(u)) = V^{-1}\sum_{k \ne 0} N_k(u)$ (for a general admissible state,
$V^{-1}\sum_{k \ne 0} N_k(u) = d(\|u\|^2 - q_0(u))$); for translation-invariant
ground states, macroscopic occupation of the zero mode coincides with
condensation in the Penrose--Onsager sense~\cite{PenroseOnsager1956}. Define
the Bogoliubov reference occupation profile
\begin{equation}\label{eq:bog-profile}
  h_k = \begin{cases}
    \dfrac{(e_k - t_k)^2}{4 t_k e_k}
      = \dfrac{1}{2}\left(\dfrac{t_k + 1/(2t_k)}{e_k} - 1\right), & k \ne 0, \\[0.8em]
    0, & k = 0,
  \end{cases}
\end{equation}
the finite-box reference density $B(\ell) = V^{-1}\sum_{k \ne 0} h_k$, the
continuum depletion constant
\begin{equation}\label{eq:cdep}
  \cdep = \frac{\Gamma(1/4)^2}{96\pi^{5/2}},
\end{equation}
and the weighted occupation distance per volume
\begin{equation}\label{eq:occ-dist}
  \Ddist_\ell(u) = \frac{1}{V} \sum_{k \ne 0} (1 + t_k)\,|N_k(u) - h_k|.
\end{equation}
Earlier density--phase calculations of the high-density momentum distribution
identified the same leading infrared singularity
$h_k \sim (4 t_k)^{-1}$~\cite{NishiyamaWatanabe1979}.

\begin{theorem}[Discrete-to-continuum Bogoliubov profile]\label{thm:bog-continuum}
Set $H = 1944\cdep$.
\begin{enumerate}
  \item For every $\ell > 0$, $(1 + t_k)h_k$ is summable over $k \in \ZZ^3$ and
  $0 \le B(\ell) \le 972\cdep$.
  \item As $\ell \to \infty$, the discrete finite-box reference sum converges
  to the exact continuum constant:
  \begin{equation}\label{eq:boxsum-limit}
    \lim_{\ell \to \infty} B(\ell) = \cdep = \frac{\Gamma(1/4)^2}{96\pi^{5/2}}.
  \end{equation}
  \item For every $\ell > 0$ and $0 < u, U$, the shell-truncated sum
  $B(\ell; u, U) = V^{-1}\sum_{u^2 \le t_k < U^2} h_k$ satisfies
  $|B(\ell; u, U) - B(\ell)| \le H u + H/U$, and consequently
  $B(\ell; u, U) \to \cdep$ along any joint limit $\ell \to \infty$,
  $u \downarrow 0$, $U \to \infty$.
\end{enumerate}
\end{theorem}

\noindent\textit{Proof sketch.}
Evaluating the radial integral directly avoids beta-function tables: applying
Fubini's theorem to $x\,\ee^{-x^4 - (xy)^4}$ on $(0, \infty)^2$ yields
$\int_0^\infty (1 + r^4)^{-1/2}\,\dd r = \Gamma(1/4)^2 / (4\sqrt{\pi})$.
Integrating the exact primitive
$\frac{\dd}{\dd r}[r(\sqrt{1+r^4} - r^2)] = 3(\sqrt{1+r^4} - r^2) - 2/\sqrt{1+r^4}$
between $0$ and $\infty$ then gives
$\int_0^\infty r^2 h(r)\,\dd r = \Gamma(1/4)^2 / (48\sqrt{\pi})$, whence
$(2\pi)^{-3}\int_{\RR^3} h(\|p\|)\,\dd p = \cdep$. Partitioning $\RR^3$ into half-open reciprocal cubes of edge $2\pi/\ell$
(mapping the origin cube to $0$), the radial envelope
$\Phi(r) = (r^2 \sqrt{1+r^4})^{-1}$ for $r > 0$ ($\Phi(0) = 0$) satisfies
$\Phi(r) \le 81\Phi(R)$ whenever $0 < r$, $0 < R \le 3r$, dominating every
lattice sample uniformly in $\ell > 0$ and yielding $B(\ell) \le 972\cdep$,
the shell bound with $H = 1944\cdep$, and~\eqref{eq:boxsum-limit} by dominated
convergence. \hfill$\square$

\section{Static-Structure Bootstrap and Discrete Foldy Energetics}\label{sec:foldy}

This section derives the volume-uniform energetic estimates that anchor all
subsequent spectral and probabilistic analysis: a self-consistent bound on the
Coulomb-weighted static structure factor, matching discrete Foldy lower and
upper ground-state energy bounds, a momentum-averaged plasmon spread rate, an
unrestricted-box one-sided depletion lower bound, and convergence of the local
one-body density kernel at bounded physical separations.

\subsection{Second-moment current identity and third-moment bootstrap}\label{subsec:bootstrap}

For an integer wave number $k \in \ZZ^3$ (with physical wave vector
$p_k = (2\pi/\ell)k$) and real amplitude $\psi$, define the longitudinal
particle-current amplitude
\begin{equation}\label{eq:current-amp}
  (J_k \psi)(x) = \sum_{i=1}^N \bigl(t_k + 2 p_k \cdot p_{x_i - k}\bigr)\,\psi(x - e_i(k)).
\end{equation}
On a real canonical ground state $\psi$ with energy $E_0 = \Eform_\ell(\psi)$,
the normalized current form $\mathcal{Q}_{\ell, E_0}(J_k \psi, J_k \psi)/N$
equals the third moment $\int \omega^3\,\dd\mu_k(\omega)$ of the density
response, while dividing by $t_k$ yields the second moment
$\int \omega^2\,\dd\nu_k(\omega)$ of the $f$-sum probability measure $\nu_k$
(higher frequency-moment sum rules for interacting Bose fluids date back
to~\cite{Puff1965}). Evaluating the current commutator
with the unsmoothed point Coulomb interaction yields a closed upper bound in
terms of the dimensionless Coulomb-weighted structure-factor deviation
\begin{equation}\label{eq:dev-def}
  \Delta_\ell(\psi) = \frac{1}{V} \sum_{q \ne 0} \frac{|S_\psi(q) - 1|}{t_q}.
\end{equation}

\begin{theorem}[Third-moment bound and uniform static bootstrap]\label{thm:bootstrap}
Set $H = 1944\cdep$, $R_{\mathrm{split}} = 1 + 12 H$, and
$\Cstat = 6 H R_{\mathrm{split}}$. Let $\psi$ be a real canonical ground state
and $S$ a complete orthonormal eigenfamily in a box $(\ell, N)$.
\begin{enumerate}
  \item For every $k \in \ZZ^3 \setminus \{0\}$, $\omega^2$ is
  $\nu_k$-integrable and
  \begin{equation}\label{eq:second-moment}
    \int_{\RR} \omega^2\,\dd\nu_k(\omega)
      = \frac{\mathcal{Q}_{\ell, E_0}(J_k\psi, J_k\psi)}{N t_k}.
  \end{equation}
  \item For every $k \in \ZZ^3 \setminus \{0\}$, the symmetrized current form
  obeys
  \begin{equation}\label{eq:third-upper}
    \mathcal{Q}_{\ell, E_0}(J_k\psi, J_k\psi)
      + \mathcal{Q}_{\ell, E_0}(J_{-k}\psi, J_{-k}\psi)
      \le 2 N t_k \left(t_k^2 + 1 - \frac{1}{N} + \frac{6 t_k \Delta_\ell(\psi)}{d}\right).
  \end{equation}
  \item Whenever $d \ge 1$, the structure-factor deviation satisfies the
  volume-uniform bound
  \begin{equation}\label{eq:dev-bound}
    \Delta_\ell(\psi) \le \Cstat,
  \end{equation}
  the kinetic energy obeys $\Kform_\ell(\psi) \le (\Cstat / 4) V$, and every
  complex canonical ground state $u$ satisfies the preliminary Poincar\'e bound
  \begin{equation}\label{eq:finite-bec}
    1 - q_0(u) \le \frac{\Cstat}{16\pi^2}\,\frac{\ell^2}{d}.
  \end{equation}
  In particular, $q_0(u) \to 1$ along any sequence with $d \to \infty$ and
  $\ell^2 / d \to 0$.
  \item Whenever $d \ge 1$ and $k \in \ZZ^3 \setminus \{0\}$, the symmetrized
  plasmon spread obeys
  \begin{equation}\label{eq:spread-pair}
    t_k (\sigma_k^2 + \sigma_{-k}^2)
      \le \frac{12 t_k^2 \Cstat}{d} - \frac{2 t_k}{N}
          + 4 e_k^3 \left(S_\psi(k) - \frac{t_k}{e_k}\right).
  \end{equation}
\end{enumerate}
\end{theorem}

\noindent\textit{Proof sketch.}
By $H^2$ regularity (Theorem~\ref{thm:ground-structure}(2)), all pair
momentum-transfer sums converge absolutely without kinetic weights. Since
$\rho_k$ commutes with the Coulomb potential, the interaction enters the third
moment through the commutator of the current $J_{\pm k}$ with $\Wform_\ell$.
For $q \in \ZZ^3 \setminus \{0\}$, the angular second difference of
$4 (p_k \cdot p_q)^2 / t_q$ (defined to vanish at $q = 0$) is bounded
algebraically by $24 t_k^2 / t_q$ (including at $q = \pm k$), while the $q = 0$
term contributes the plasma shift $+1 - 1/N$, producing~\eqref{eq:third-upper}.
Since the Bijl--Feynman density trial state~\cite{Bijl1940,Feynman1954} has
excitation energy $t_k / S_\psi(k)$, Cauchy--Schwarz on $\nu_k$ yields
$t_k / S_\psi(k) \le (\int \omega^2\,\dd\nu_k)^{1/2}$, which bounds the negative
part of $(S_\psi(q) - 1)/t_q$ for $t_q \ge 1$. Since
$\Eform_\ell(\psi) \le \Eform_\ell(\psi_{\mathrm{flat}}) = 0$ implies
$\sum_{q \ne 0} (S_\psi(q) - 1)/t_q \le 0$, splitting the sum of
$|(S_\psi(q) - 1)/t_q| - (S_\psi(q) - 1)/t_q$ at $u = R_{\mathrm{split}}$ gives
$\Delta_\ell(\psi) \le 2 H u + (1 + 6 \Delta_\ell(\psi)/d)(H/u)$. Because
$6 H / R_{\mathrm{split}} \le 1/2$ and $d \ge 1$, the term
$\frac{1}{2}\Delta_\ell(\psi)$ absorbs into the left-hand side, proving
$\Delta_\ell(\psi) \le \Cstat$. Inequality~\eqref{eq:finite-bec} then follows
from $(2\pi/\ell)^2 N(1 - q_0) \le \Kform_\ell$. Finally, integrating the exact
cubic inequality $\omega(\omega - e_k)^2 \le \omega^3 - 3 e_k^2 \omega + 2 e_k^3$
(which differs from the right-hand side by $2 e_k(\omega - e_k)^2 \ge 0$)
against $\mu_k + \mu_{-k}$ and substituting~\eqref{eq:fsum-rule}
and~\eqref{eq:third-upper} gives~\eqref{eq:spread-pair}. \hfill$\square$

\subsection{Volume-uniform discrete Foldy lower and upper bounds}\label{subsec:foldy-bounds}

For any coupling $g \ge 0$ and box side $\ell > 0$, define the discrete
Bogoliubov--Foldy zero-point sum
\begin{equation}\label{eq:foldy-sum}
  \EF(\ell, g) = \sum_{q \ne 0} \frac{1}{2}
    \left(\sqrt{g + t_q^2} - t_q - \frac{g}{2 t_q}\right),
\end{equation}
where the self-energy $-g/(2 t_q)$ is subtracted term by term at every nonzero
mode. Set $\Cslope = 3\Cstat H$, and for each shell depth $m \in \NN$ define
the trial error function
\begin{equation}\label{eq:trial-cost}
  \eta_{\mathrm{F}}(d, m) = H\,2^{-m} + \frac{C_{\mathrm{trial}}(m)}{d},
  \qquad
  C_{\mathrm{trial}}(m) = \frac{2H + 1}{2} H + 8(2m + 1) H^2.
\end{equation}

\begin{theorem}[Discrete Foldy energy bounds and averaged spread]\label{thm:foldy}
Let $\psi$ be a real canonical ground state and $S$ a complete eigenfamily in a
box $(\ell, N)$.
\begin{enumerate}
  \item \emph{(Foldy lower bound.)} Whenever $d \ge 1$,
  \begin{equation}\label{eq:foldy-lower}
    \EF(\ell, 1) - \frac{\Cslope}{d}\,V \le \Eform_\ell(\psi).
  \end{equation}
  \item \emph{(Foldy upper bound.)} Whenever $\ell \ge 1$, for every integer
  $m \in \NN$,
  \begin{equation}\label{eq:foldy-upper}
    \Eform_\ell(\psi) \le \EF(\ell, 1) + \eta_{\mathrm{F}}(d, m)\,V.
  \end{equation}
  \item \emph{(Weighted static structure factor and averaged plasmon spread.)}
  There exists an explicit constant $\Cresp > 0$ (determined solely by $\cdep$)
  such that whenever $\ell \ge 1$ and $d \ge 1$, for every $m \in \NN$ and
  $\delta \in (0, 1]$,
  \begin{equation}\label{eq:uniform-static}
    \frac{1}{V} \sum_{k \ne 0} \frac{|S_\psi(k) - t_k/e_k|}{t_k}
      \le \frac{4\bigl(\eta_{\mathrm{F}}(d, m) + \Cslope / d + \delta^2 H\bigr)}{\delta}
        + \frac{2\Cslope}{d},
  \end{equation}
  and the momentum-averaged plasmon spread obeys
  \begin{equation}\label{eq:spread-rate}
    \frac{1}{V} \sum_{q \ne 0} \frac{\sigma_q^2}{e_q^3}
      \le \Cresp \sqrt{\frac{1 + \log d}{d}}.
  \end{equation}
  In particular, for every $\varepsilon > 0$ there exists $D(\varepsilon)$ such
  that both left-hand sides of~\eqref{eq:uniform-static} and~\eqref{eq:spread-rate}
  lie below $\varepsilon$ for all $\ell \ge 1$ and $d \ge D(\varepsilon)$.
\end{enumerate}
\end{theorem}

\noindent\textit{Proof sketch.}
For the lower bound~\eqref{eq:foldy-lower}, rescale the side length
$\ell \mapsto r \ell$ at fixed $N$ ($r \in (0, 1]$). Under this scaling the
coupled quadratic form obeys $\Kform_\ell + r^4 \Wform_\ell = r^2 \Eform_{r\ell}$
at rescaled density $d / r^3 \ge d \ge 1$, so Theorem~\ref{thm:bootstrap}(3)
gives a uniform lower bound on the discrete interaction slope at $g = r^4$.
Summing right-endpoint variational finite differences across a mesh of step
$w \le \varepsilon^4$ from $g = 0$ to $g = 1$ and sending $\varepsilon \downarrow 0$
yields~\eqref{eq:foldy-lower} without assuming differentiability of the ground
energy with respect to $g$.

For the upper bound~\eqref{eq:foldy-upper}, restrict the occupied nonzero
momentum modes of a canonical fixed-$N$ trial state to a finite
reflection-symmetric shell $B = \{k \in \ZZ^3 : 2^{-2m} \le t_k < R^2\}$,
placing nonzero amplitudes exclusively on paired configurations with equal
occupations $n_k = n_{-k}$ and signed factorial weights proportional to
$(-1)^{\lfloor n_0/2 \rfloor}\sqrt{n_0!\prod_{k \in B} z_k^{n_k} n_k!}$
calibrated to $h_k$. Exact factorial recurrences control the depletion factor
at $n_0 = 0, 1$, while a dyadic convolution estimate bounds the quartic
exchange and pair remainder by $C_{\mathrm{trial}}(m) V / d$. Sending the
ultraviolet cutoff $R \to \infty$ at fixed box yields~\eqref{eq:foldy-upper}.

Comparing~\eqref{eq:foldy-lower} and~\eqref{eq:foldy-upper} bounds the excess
static structure factor $S_\psi(k) - t_k/e_k$ through a finite-difference
perturbation in $g$, yielding~\eqref{eq:uniform-static}. Optimizing the shell depth $m \asymp \log d$ and finite-difference step
$\delta$ and combining with the modewise spread pair
inequality~\eqref{eq:spread-pair} gives~\eqref{eq:spread-rate}. \hfill$\square$

(Earlier correlated-basis calculations investigated higher-order predictions
for both the excitation spectrum and the static structure
factor~\cite{BhattacharyyaWoo1973}.) As an immediate corollary
of~\eqref{eq:spread-rate} and Chebyshev's inequality
on the probability measure $\nu_k$, retaining a single mode
$k \in \ZZ^3 \setminus \{0\}$ gives the volume-dependent window tail
\begin{equation}\label{eq:window-rate}
  \nu_k\bigl(\{\omega : |\omega - e_k| \ge \varepsilon\}\bigr)
    \le \frac{\Cresp e_k^3 V}{\varepsilon^2}\sqrt{\frac{1 + \log d}{d}}
  \qquad (\ell, d \ge 1,\ \varepsilon > 0),
\end{equation}
which already forces concentration on bounded momentum bands whenever
$V^2 (1 + \log d)/d \to 0$. Removing the volume factor $V$ from~\eqref{eq:window-rate}
is the subject of Section~\ref{sec:plasmon}.

\subsection{Mesoscopic depletion bounds and the local one-body kernel}\label{subsec:one-sided}

The Foldy energy comparison directly controls the modewise energy balance
$\beta_k = t_k (N_k(u) - h_k) + (S_\psi(k) - t_k/e_k)/(4 t_k)$ ($k \ne 0$,
where $\psi$ is a real canonical ground state associated with $u$): for
$\ell \ge 1$, $P \ge 1$, and $P^4 \le d$,
\begin{equation}\label{eq:balance-inter}
  \frac{1}{V} \sum_{k \ne 0} |\beta_k|
    \le X := \frac{\Cvar + 2 H\,d(1 - q_0(u))}{P^3},
\end{equation}
and combining~\eqref{eq:balance-inter} with the static-structure-factor bound
$V^{-1}\sum_{k \ne 0} t_k^{-1}|S_\psi(k) - t_k/e_k| \le C_{\mathrm{stat,r}} / P$
from Theorem~\ref{thm:foldy}(3) yields the intermediate kinetic-weighted
occupation estimate
\begin{equation}\label{eq:kin-inter}
  \frac{1}{V} \sum_{k \ne 0} t_k\,|N_k(u) - h_k|
    \le \frac{\Cvar + 2 H\,d(1 - q_0(u))}{P^3} + \frac{C_{\mathrm{stat,r}}}{4P},
\end{equation}
where $\Cvar, C_{\mathrm{stat,r}} > 0$ depend solely on $\cdep$. We call
$(\ell, N, P)$ \emph{mesoscopic} if $\ell \ge 1$, $P \ge 1$, $P^4 \le d$,
$\ell^2 / P^3 \le 1$, and $4 H (\ell^2 / P^3) \le 1$.

\begin{theorem}[Mesoscopic depletion and one-sided bounds]\label{thm:mesoscopic}
There exist explicit positive constants $\Cnum$ and
$\Cbal = \Cvar + 2 H \Cnum$ (determined solely by $\cdep$) such that, setting
\[
  \mathcal{K}(P) = \frac{\Cbal}{P^3} + \frac{C_{\mathrm{stat,r}}}{4P},
  \qquad
  \mathcal{N}(\ell, P, u) = 2 H u + \frac{\ell^2 \Cbal}{P^3} + \frac{\mathcal{K}(P)}{u^2},
\]
the following hold:
\begin{enumerate}
  \item \emph{(Explicit mesoscopic bounds.)} Whenever $(\ell, N, P)$ is
  mesoscopic and $u > 0$, every complex canonical ground state $f$ obeys
  $d(1 - q_0(f)) \le \Cnum$,
  $|d(1 - q_0(f)) - B(\ell)| \le \mathcal{N}(\ell, P, u)$, and
  $\Ddist_\ell(f) \le \mathcal{N}(\ell, P, u) + \mathcal{K}(P)$. Consequently,
  along any limit with $\ell \ge 1$, $d \to \infty$, and
  $\ell^2 / d^{3/4} \to 0$, both $d(1 - q_0(f)) - B(\ell)$ and
  $\Ddist_\ell(f)$ tend to $0$ (and $d(1 - q_0(f)) \to \cdep$ if also
  $\ell \to \infty$).
  \item \emph{(Unrestricted-box one-sided lower bound.)} For every $\ell \ge 1$,
  $P \ge 1$ with $P^4 \le d$, $u > 0$, and every complex canonical ground state
  $f$,
  \begin{equation}\label{eq:lower-all-boxes}
    B(\ell) - d(1 - q_0(f)) \le H u + \frac{\mathcal{K}(P)}{u^2}.
  \end{equation}
  Hence $\max(0, B(\ell) - d(1 - q_0(f))) \to 0$ uniformly over $\ell \ge 1$ as
  $d \to \infty$, and in every joint limit $\ell, d \to \infty$ one has
  $\liminf d(1 - q_0(f)) \ge \cdep$. Moreover, whenever the opposite one-sided
  error $\max(0, d(1 - q_0(f)) - B(\ell))$ also vanishes as $d \to \infty$, the
  full weighted occupation distance $\Ddist_\ell(f)$ vanishes as well.
  \item \emph{(Local one-body kernel.)} For any sequence of boxes with
  $\ell_i \ge 1$ and $d_i \to \infty$, complex ground states $u_i$, and bounded
  physical displacements $y_i \in \RR^3$ ($\|y_i\| \le L$),
  \begin{equation}\label{eq:local-one-body}
    \lim_{i} \frac{1}{V_i} \sum_{k \in \ZZ^3}
      \bigl(1 - \cos(y_i \cdot p_{k, \ell_i})\bigr)\bigl(N_k(u_i) - h_k\bigr) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

The noncircular logic of Theorem~\ref{thm:mesoscopic} is worth emphasizing. In
part~(1), absorption occurs at the level of~\eqref{eq:balance-inter} rather
than~\eqref{eq:kin-inter} (which would leave an unabsorbed $\ell^2 / P$ term):
since $t_k N_k \le \frac{1}{2} + \max(0, \beta_k)$ for every $k \ne 0$,
splitting at $t_k < 1$ and $t_k \ge 1$ and applying $\hat{g}_\ell(k) \le \ell^2$
together with $\Kform_\ell/V \le \Cstat/4$ yields
$d(1 - q_0) \le H + \Cstat/4 + \ell^2 X$. Under the mesoscopic hypotheses
$\ell^2/P^3 \le 1$ and $4 H \ell^2/P^3 \le 1$, the term $\frac{1}{2} d(1 - q_0)$
absorbs into the left-hand side to give
$d(1 - q_0) \le 2(H + \Cstat/4 + \Cvar) = \Cnum$, which then reduces
both~\eqref{eq:balance-inter} and~\eqref{eq:kin-inter} to $\Cbal/P^3$ and
$\mathcal{K}(P)$. In part~(2), no upper bound on $\ell$ is assumed:~\eqref{eq:lower-all-boxes}
follows by a direct case split (if $d(1 - q_0) \ge \Cnum$, then
$B(\ell) - d(1 - q_0) \le 0$ holds trivially since
$B(\ell) \le 972\cdep \le \Cnum$; otherwise $d(1 - q_0) \le \Cnum$ feeds back
into~\eqref{eq:kin-inter}). Likewise, part~(3) is proved independently of the depletion bound via modulated gradients
and the heat semigroup, because $1 - \cos(y_i \cdot p_{k,\ell_i}) \le \frac{1}{2} L^2 t_k$
automatically supplies the missing kinetic weight at bounded displacements.
Thus all-box condensation and exact depletion reduce completely to ruling out
excess occupation in a shrinking punctured momentum ball $0 < \|p_k\| < u$
uniformly over all $\ell \ge 1$.

\section{Plasmon Concentration Across All Nonzero Momenta}\label{sec:plasmon}

We now eliminate the volume factor $V$ from the averaged spread bound of
Section~\ref{sec:foldy} and prove uniform relative concentration of the
longitudinal density $f$-sum measure $\nu_p$ at the plasmon--Bogoliubov
dispersion $e_p = \sqrt{1 + \|p\|^4}$ across all boxes $\ell \ge 1$ and every
nonzero reciprocal vector $p \ne 0$, alongside uniform absolute concentration
on every bounded momentum band.

\subsection{Volume-uniform Hessian and contact-deficit bounds}\label{subsec:hessian}

For any particle label $i \in \{1, \dots, N\}$, coordinate $a \in \{1, 2, 3\}$,
and real amplitude $f$, write $(p_{i,a} f)(x) = p_{x_i, a}\, f(x)$ for the
$(i, a)$-momentum component, $\Kform_{\ell, i}(f) = \sum_x t_{x_i} f(x)^2$ for
the kinetic energy of particle $i$,
\begin{equation}\label{eq:hessian-def}
  \mathcal{H}_{\mathrm{mom}}(\psi)
    = \sum_{i=1}^N \sum_{a=1}^3
      \mathcal{Q}_{\ell, E_0}(p_{i,a}\psi, p_{i,a}\psi),
  \qquad
  M_4(\psi) = \sum_{x \in (\ZZ^3)^N} \left(\sum_{i=1}^N t_{x_i}^2\right) \psi(x)^2,
\end{equation}
for the momentum Hessian form and fourth kinetic moment, and, for every
$f \in \Htwo(\ell)$ (more generally, whenever the series converges absolutely),
$\mathcal{C}(f) = \sum_{q \in \ZZ^3} \Pi(f, f; q)$ for the pair contact sum.
Set $\Cpack = 32(1 + H)\ee^{12\pi^2} + 6\pi^2$,
$\Csamp = 256(1 + H)^2\ee^{12\pi^2}$, and
$\Chess = 8 + \Csamp + (8 + 3(\Cpack + 1/2))(\Cstat / 4)$.

\begin{theorem}[Volume-uniform Hessian and contact-deficit estimates]\label{thm:hessian}
Let $\psi$ be a real canonical ground state in a box $(\ell, N)$ with energy
$E_0 = \Eform_\ell(\psi)$.
\begin{enumerate}
  \item \emph{(Labeled kinetic domination.)} For $\ell \ge 1$, every
  unsymmetrized $f \in \Hdom(\ell)$, and every label $i \in \{1, \dots, N\}$,
  \[
    \Kform_{\ell, i}(f)
      \le \mathcal{Q}_{\ell, E_0}(f, f) + \Bigl(\Cpack + \tfrac{1}{2}\Bigr)\|f\|^2.
  \]
  \item \emph{(Contact identity and fourth moment.)} Every $f \in \Htwo(\ell)$
  satisfies $\mathcal{C}(f) \ge 0$, and on the ground state $\psi$,
  \begin{equation}\label{eq:hessian-id}
    \mathcal{H}_{\mathrm{mom}}(\psi) = \frac{N(N - 1) - \mathcal{C}(\psi)}{4N}
      \in \left[0, \frac{N - 1}{4}\right],
  \end{equation}
  while for $\ell \ge 1$,
  $M_4(\psi) \le \mathcal{H}_{\mathrm{mom}}(\psi) + (\Cpack + 1/2)\Kform_\ell(\psi)$.
  \item \emph{(Subextensive rate.)} Whenever $\ell \ge 1$, $R \ge 1$, and
  $R^7 \le d$,
  \begin{equation}\label{eq:uniform-hessian}
    \mathcal{H}_{\mathrm{mom}}(\psi) + M_4(\psi) \le \frac{\Chess N}{R^4},
    \qquad
    0 \le \frac{N(N - 1) - \mathcal{C}(\psi)}{N^2} \le \frac{4\Chess}{R^4}.
  \end{equation}
\end{enumerate}
\end{theorem}

The key mechanism behind~\eqref{eq:uniform-hessian} is a momentum-sampling
lower bound on $\mathcal{C}(f)$ for arbitrary $f \in \Htwo(\ell)$ when
$\ell \ge 1$: for every $R \ge 1$ and $\varepsilon > 0$,
\[
  \Bigl((1 - 2\varepsilon) N^2 - N \Csamp (R\ell)^3\Bigr)\|f\|^2
    \le \mathcal{C}(f)
      + \frac{N}{\varepsilon}\left(\frac{32}{R^2}\Kform_\ell(f)
          + \frac{8}{R^4} M_4(f)\right).
\]
Choosing $R^7 \le d$ ensures $(R\ell)^3 \le N / R^4$, so the per-particle
momentum sum $(\mathcal{H}_{\mathrm{mom}}(\psi) + M_4(\psi))/N$ and the
normalized contact deficit $(N(N - 1) - \mathcal{C}(\psi))/N^2$ both decay as
$O(R^{-4})$ uniformly in the box volume.

\subsection{Weak density acceleration and localized force residuals}\label{subsec:residuals}

To analyze individual modes $k \in \ZZ^3 \setminus \{0\}$ (writing
$p = p_k = (2\pi/\ell)k$), introduce the kinetic stress pairing
\begin{equation}\label{eq:kin-stress}
  \mathcal{S}_{\mathrm{kin}}(k; f, g)
    = \sum_{i=1}^N \sum_{x \in (\ZZ^3)^N}
      \Bigl((t_k + 2 p_k \cdot p_{x_i})^2 - t_k^2\Bigr)\,f(x)\,g(x + e_i(k)),
\end{equation}
and the Coulomb force pairing
\begin{equation}\label{eq:force-form}
  \mathcal{F}(k; f, g)
    = \Wform_\ell(J_k f, g) + \Wform_\ell(f, J_{-k} g).
\end{equation}
For any reciprocal cutoff $P > 0$, define the tapered density-force amplitude
\begin{equation}\label{eq:tapered-force}
  (F_{P, k}\psi)(x) = \frac{1}{N} \sum_{q \ne 0}
    \frac{p_k \cdot p_q}{t_q} \max\left(0, 1 - \frac{t_q}{P^2}\right)
    \bigl(\rho_{k - q} \rho_q \psi\bigr)(x),
\end{equation}
together with the longitudinal stress amplitude
$(L_k f)(x) = \sum_{j=1}^N (p_k \cdot p_{x_j})\bigl(p_k \cdot p_{x_j - k}\bigr) f(x - e_j(k))$
and the residual short-range pairing
$\mathcal{R}_{P, k}(\psi, g) = \mathcal{S}_{\mathrm{kin}}(k; \psi, g) + \mathcal{F}(k; \psi, g) - \langle g, F_{P, k}\psi\rangle$.
For any real multiplier $w : \ZZ^3 \to \RR$ for which the following series
converges absolutely (which holds for the capped reciprocal multiplier $w_P$
and the physical-ball multiplier $w_{\chi, R}$ used in
Theorem~\ref{thm:residuals} below), define the spectral line
\begin{equation}\label{eq:gen-line}
  \mathcal{L}_w(k; \psi, g)
    = \sum_{q \ne 0} \frac{w(q)}{4N}
      \Bigl(4\bigl(\Pi(g, L_k\psi; q) - \Pi(\psi, L_{-k}g; q)\bigr)
        + \omega_g\bigl(\Pi(J_k\psi, g; q) + \Pi(\psi, J_{-k}g; q)\bigr)\Bigr).
\end{equation}

\begin{theorem}[Weak acceleration identity and localized short-range residuals]\label{thm:residuals}
Let $\psi$ be a real canonical ground state with energy $E_0$ and $S$ a
complete orthonormal eigenfamily in a box $(\ell, N)$. Write
$\omega_g = \Eform_\ell(g) - E_0$ for $g \in S$.
\begin{enumerate}
  \item \emph{(Exact weak acceleration identity.)} For every $k \in \ZZ^3$ and
  every $g \in S$,
  \begin{equation}\label{eq:accel-line}
    (\omega_g^2 - e_k^2)\,\langle g, \rho_k \psi\rangle
      = \mathcal{S}_{\mathrm{kin}}(k; \psi, g)
        + \mathcal{F}(k; \psi, g) - \langle g, \rho_k \psi\rangle.
  \end{equation}
  Moreover, $\langle g, F_{P, k}\psi\rangle \to \mathcal{F}(k; \psi, g)$ as
  $P \to \infty$ for every $g \in \Hdom(\ell)$.
  \item \emph{(Long-range force approximation and reciprocal collision source.)}
  There exist explicit constants $\Cforce, \Ccore > 0$ (determined by $\cdep$)
  such that whenever $\ell \ge 1$, $k \ne 0$, $P \ge 1$, $P^{11} \le d$, and
  $t_k \le P^2$, the difference $f = F_{P, k}\psi - \rho_k\psi$ belongs to
  $\Hsym(\ell)$ with
  $\mathcal{Q}_{\ell, E_0}(f, f) \le N t_k e_k^2 (\Cforce / P^4)$, the spectral
  sums below converge, and
  \begin{equation}\label{eq:spread-res}
    \sigma_k^2 \le \frac{2}{N t_k} \sum_{g \in S}
      \frac{\omega_g}{(\omega_g + e_k)^2}\,\mathcal{R}_{P, k}(\psi, g)^2
      + \frac{2\Cforce}{P^4}.
  \end{equation}
  Separating the regular kinetic stress further isolates the capped short-range
  reciprocal multiplier $w_P(q) = \hat{g}_\ell(q)\min(1, t_q / P^2)$ inside
  the spectral sum (with elastic terms $\omega_g = 0$ set to $0$):
  \begin{equation}\label{eq:collision-bound}
    \sigma_k^2 \le \frac{4}{N t_k} \sum_{\substack{g \in S \\ \omega_g > 0}}
      \frac{\mathcal{L}_{w_P}(k; \psi, g)^2}{\omega_g (\omega_g + e_k)^2}
      + \frac{\Ccore}{P^4}.
  \end{equation}
  \item \emph{(Physical-ball localization.)} There exist a smooth radial cutoff
  $\chi \in C^\infty(\RR)$ satisfying $0 \le \chi \le 1$, $\chi(r) = 1$ for
  $|r| \le 1/2$, and $\chi(r) = 0$ for $|r| \ge 1$, absolute constants
  $A > 0$, $B \ge 0$, and a positive function $C(R, M) > 0$ such that whenever
  $\ell \ge 1$, $k \ne 0$, $0 < R < \ell/2$, $P \ge 1$, $P^{11} \le d$, and
  $t_k \le M \le P^2$, the spectral sum below converges and
  \begin{equation}\label{eq:physical-res}
    \sigma_k^2 \le 4\left(
      \frac{1}{N t_k}\sum_{\substack{g \in S \\ \omega_g > 0}}
      \frac{\mathcal{L}_{w_{\chi, R}}(k; \psi, g)^2}{\omega_g (\omega_g + e_k)^2}
      + \frac{A}{P^4} + \frac{C(R, M)}{d} + B R^4
    \right),
  \end{equation}
  where $w_{\chi, R}(q) = (4\pi)^{-1}\int_{\RR^3}\cos(x \cdot p_q)\,\chi(\|x\|/R)\|x\|^{-1}\,\dd x$
  for $q \ne 0$ (Lebesgue integral on $\RR^3$) and $w_{\chi, R}(0) = 0$.
\end{enumerate}
\end{theorem}

Controlling the electric-field terms that enter~\eqref{eq:spread-res}--\eqref{eq:physical-res}
relies on two volume-uniform labeled sampling inequalities. First, for any
lower bound $E$ of $\Eform_\ell$ on the full labeled domain $\Hdom(\ell)$, any
$\ell, d \ge 1$, and any labeled family $(v_i)_{i=1}^N \subset \Hdom(\ell)$,
\begin{equation}\label{eq:synth-bound}
  \sum_{q \in \ZZ^3} \frac{1}{(1 + t_q)^2}
    \left\|\sum_{i=1}^N v_i(\cdot - e_i(q))\right\|^2
    \le 16 N \sum_{i=1}^N \Bigl(\mathcal{Q}_{\ell, E}(v_i, v_i)
      + C_{\mathrm{field}}\|v_i\|^2\Bigr),
\end{equation}
with $C_{\mathrm{field}} = \Cpack + 1/2 + 1 + H$. Second, writing
$(\mathrm{shift}_{i, q} h)(x) = h(x + e_i(q))$ (opposite to the shift in
$\rho_q$), for $\ell, d \ge 1$, $P > 0$, any finite set $\mathcal{F} \subset \ZZ^3$
with $t_q \le P^2$ for all $q \in \mathcal{F}$, and real coefficients
$c_q \in \RR$ obeying $c_q^2 \le \hat{g}_\ell(q)$ (which forces $c_0 = 0$ if
$0 \in \mathcal{F}$), the tagged electric field satisfies
$\sum_{i=1}^N \|\sum_{q \in \mathcal{F}} c_q\,\mathrm{shift}_{i, q}(\rho_q\psi)\|^2 \le N^2 V\,C_{\mathrm{el}}(P)$.
To bound the singular short-range pair collisions remaining inside
$\mathcal{L}_{w_{\chi, R}}$, we also require volume-uniform control of
short-range $1/(d r)$ sums weighted by particle velocities.

\begin{theorem}[Volume-uniform short-range velocity weight]\label{thm:velocity}
There exists a positive function $C_{\mathrm{vel}} : \RR \to (0, \infty)$ such
that for every box $(\ell, N)$ with $\ell \ge 1$, every complex canonical
ground state $u$, and all parameters $0 < R < \ell/2$ and $P \ge 1$ with
$P^7 \le d$, there exist gradient representatives
$D_{i, a} \in L^2((\TT^3)^N, \mHaar; \CC)$ of $k \mapsto p_{k_i, a}\,u(k)$
for all $(i, a) \in \{1, \dots, N\} \times \{1, 2, 3\}$ such that
\begin{equation}\label{eq:velocity-bound}
  \sum_{i=1}^N \sum_{a=1}^3 \int_{(\TT^3)^N}
    \left(\frac{1}{d}\sum_{\substack{j=1 \\ j \ne i}}^N
      \frac{\mathbf{1}_{0 < |X_i - X_j|_\ell \le R}}{|X_i - X_j|_\ell}\right)^2
    |D_{i, a}(X)|^2\,\dd\mHaar(X)
  \le \frac{N\,C_{\mathrm{vel}}(R)}{P^2},
\end{equation}
where the indicator quotient is defined to be $0$ at coincidence
$|X_i - X_j|_\ell = 0$.
\end{theorem}

The proof of~\eqref{eq:velocity-bound} combines crossed-incidence bounds for
up to five distinct particle labels with a divergence-based localized Hardy
inequality whose gradient prefactor $4$ is completely independent of the number
of spectator particles, applied together with the fourth-moment estimate of
Theorem~\ref{thm:hessian}(3).

\subsection{Bounded-band and all-frequency plasmon concentration}\label{subsec:all-mode}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[xshift=0cm, yshift=0cm]
    \def\xmin{0} \def\xmax{2.2}
    \def\ymin{0} \def\ymax{5.2}
    \def\sx{2.55} 
    \def\sy{0.96} 

    \draw[lightgray, densely dashed, line width=0.5pt]
      ({1.0*\sx}, 0) -- ({1.0*\sx}, {\ymax*\sy});

    \draw[midgray, dashed, line width=0.9pt]
      plot[domain=0:2.2, samples=60] ({\x*\sx}, {(\x*\x)*\sy});

    \draw[plasmaink, solid, line width=1.35pt]
      plot[domain=0:2.2, samples=70] ({\x*\sx}, {sqrt(1 + \x*\x*\x*\x)*\sy});

    \draw[accentink, dashdotted, line width=1.2pt]
      plot[domain=0:1.0, samples=30] ({\x*\sx}, {(\x*\x)*\sy})
      -- plot[domain=1.0:2.2, samples=35] ({\x*\sx}, {(1/\x)*\sy});

    \fill[plasmaink] (0, {1.0*\sy}) circle (1.9pt);
    \fill[plasmaink] ({1.0*\sx}, {1.4142*\sy}) circle (1.9pt);
    \fill[accentink] ({1.0*\sx}, {1.0*\sy}) circle (1.9pt);
    \draw[accentink, fill=white, line width=0.8pt] (0, 0) circle (1.8pt);

    \draw[black, line width=0.7pt] (0,0) rectangle ({\xmax*\sx}, {\ymax*\sy});

    \foreach \x in {0, 0.5, 1.0, 1.5, 2.0} {
      \draw[black, line width=0.6pt] ({\x*\sx}, 0) -- ({\x*\sx}, 0.13);
      \draw[black, line width=0.6pt] ({\x*\sx}, {\ymax*\sy}) -- ({\x*\sx}, {\ymax*\sy - 0.13});
      \node[below=3pt] at ({\x*\sx}, 0) {\scriptsize $\x$};
    }
    \foreach \x in {0.25, 0.75, 1.25, 1.75} {
      \draw[black, line width=0.45pt] ({\x*\sx}, 0) -- ({\x*\sx}, 0.075);
      \draw[black, line width=0.45pt] ({\x*\sx}, {\ymax*\sy}) -- ({\x*\sx}, {\ymax*\sy - 0.075});
    }
    \foreach \y in {0, 1, 2, 3, 4, 5} {
      \draw[black, line width=0.6pt] (0, {\y*\sy}) -- (0.13, {\y*\sy});
      \draw[black, line width=0.6pt] ({\xmax*\sx}, {\y*\sy}) -- ({\xmax*\sx - 0.13}, {\y*\sy});
      \node[left=3pt] at (0, {\y*\sy}) {\scriptsize $\y$};
    }
    \foreach \y in {0.5, 1.5, 2.5, 3.5, 4.5} {
      \draw[black, line width=0.45pt] (0, {\y*\sy}) -- (0.075, {\y*\sy});
      \draw[black, line width=0.45pt] ({\xmax*\sx}, {\y*\sy}) -- ({\xmax*\sx - 0.075}, {\y*\sy});
    }

    \node[anchor=north west] at (0.16, {\ymax*\sy - 0.14}) {\textbf{(a)}};

    \draw[plasmaink, solid, line width=1.35pt] (0.28, 4.18) -- (0.85, 4.18);
    \node[anchor=west, inner sep=1pt] at (0.94, 4.18) {\scriptsize $e_p = \sqrt{1+\|p\|^4}$};

    \draw[midgray, dashed, line width=0.9pt] (0.28, 3.74) -- (0.85, 3.74);
    \node[anchor=west, inner sep=1pt] at (0.94, 3.74) {\scriptsize $t_p = \|p\|^2$};

    \draw[accentink, dashdotted, line width=1.2pt] (0.28, 3.30) -- (0.85, 3.30);
    \node[anchor=west, inner sep=1pt] at (0.94, 3.30) {\scriptsize $\|p\|^2 / \max(1,\|p\|)^3$};

    \node[anchor=south west, plasmaink] at (0.08, {1.12*\sy}) {\scriptsize $e_p \to 1$};
    \node[anchor=east, midgray] at ({0.95*\sx}, {2.22*\sy}) {\scriptsize $\|p\| = 1$};
    \node[anchor=south, accentink] at ({1.68*\sx}, {0.92*\sy}) {\scriptsize $O(\|p\|^{-1})$};
    \node[anchor=south, accentink] at ({0.44*\sx}, {0.36*\sy}) {\scriptsize $O(\|p\|^2)$};

    \node[below=14pt] at ({1.1*\sx}, 0) {Wave number $\|p\|$ (plasma units)};
    \node[rotate=90, anchor=south] at (-0.64, {2.6*\sy}) {Energy / spread factor};
  \end{scope}

  \begin{scope}[xshift=6.75cm, yshift=0.1cm]
    \node[anchor=north west] at (-0.15, 4.92) {\textbf{(b)}};
    \node[anchor=north] at (3.45, 4.86) {\scriptsize Dyadic blocks $e_p\kappa^6 \le \omega + e_p < e_p(2\kappa)^6$};

    \draw[->, black, line width=0.75pt, >=Stealth] (0.2, 3.02) -- (6.35, 3.02);
    \node[anchor=west] at (6.40, 3.02) {\scriptsize $\omega$};

    \fill[plasmafill] (0.55, 3.02) rectangle (2.35, 3.74);
    \draw[plasmaink, line width=0.7pt] (0.55, 3.02) -- (0.55, 3.74);
    \draw[plasmaink, line width=0.7pt] (2.35, 3.02) -- (2.35, 3.74);
    \draw[plasmaink, densely dashed, line width=1.2pt] (1.05, 3.02) -- (1.05, 4.02);
    \draw[plasmaink, fill=white, line width=0.9pt] (1.05, 4.02) circle (1.9pt);
    \node[above=1.5pt, plasmaink] at (1.05, 4.02) {\scriptsize $e_p$};

    \fill[accentfill] (2.35, 3.02) rectangle (4.10, 3.52);
    \draw[accentink, line width=0.7pt] (2.35, 3.02) -- (2.35, 3.52);
    \draw[accentink, line width=0.7pt] (4.10, 3.02) -- (4.10, 3.52);

    \fill[purplefill] (4.10, 3.02) rectangle (5.75, 3.36);
    \draw[purpleink, line width=0.7pt] (4.10, 3.02) -- (4.10, 3.36);
    \draw[purpleink, line width=0.7pt] (5.75, 3.02) -- (5.75, 3.36);

    \draw[black, line width=0.6pt] (0.55, 2.95) -- (0.55, 3.09);
    \node[below=2pt] at (0.55, 2.95) {\scriptsize $0$};
    \node[below=2pt] at (1.45, 2.95) {\scriptsize $\kappa = 1$};
    \node[below=2pt] at (3.22, 2.95) {\scriptsize $\kappa = 2$};
    \node[below=2pt] at (4.92, 2.95) {\scriptsize $\kappa = 4$};

    \node[anchor=center, plasmaink] at (1.70, 3.38) {\scriptsize $r_1$};
    \node[anchor=center, accentink] at (3.22, 3.27) {\scriptsize $r_2$};
    \node[anchor=center, purpleink] at (4.92, 3.19) {\scriptsize $r_4$};

    \node[anchor=west] at (0.20, 2.28) {\scriptsize Smoothing radius: $r_\kappa = (16 P v \kappa^2)^{-1}$,\quad $v = \max(1, \|p\|)$};
    \node[anchor=west] at (0.20, 1.88) {\scriptsize Block ratio: source $O(\kappa^{10}) \times$ weight $\kappa^{-12} = O(\kappa^{-2})$};

    \draw[midgray, dashed, line width=0.7pt] (2.25, 0.72) circle (0.78cm);
    \fill[plasmaink] (1.88, 0.72) circle (2.3pt);
    \fill[accentink] (2.62, 0.72) circle (2.3pt);
    \draw[->, plasmaink, line width=1.0pt, >=Stealth] (1.88, 0.72) -- (1.32, 0.90);
    \draw[->, accentink, line width=1.0pt, >=Stealth] (2.62, 0.72) -- (3.18, 0.54);
    \node[below=3pt, plasmaink] at (1.88, 0.64) {\scriptsize $X_i$};
    \node[below=3pt, accentink] at (2.62, 0.64) {\scriptsize $X_j$};
    \draw[<->, black, line width=0.55pt, >=Stealth] (2.25, 0.72) -- (2.93, 1.12);
    \node[anchor=south west, inner sep=1pt] at (2.92, 1.07) {\scriptsize $r_\kappa$};

    \node[anchor=west] at (3.65, 1.06) {\scriptsize Transport shift + skew div.};
    \node[anchor=west] at (3.65, 0.68) {\scriptsize cancel leading $1/r^2$ force;};
    \node[anchor=west] at (3.65, 0.30) {\scriptsize close-pair support gains $r_\kappa^7$};
  \end{scope}
\end{tikzpicture}
\caption{Longitudinal plasmon dispersion and dyadic-block spectral concentration.
\textbf{(a)} Exact Bogoliubov--plasmon dispersion $e_p = \sqrt{1 + \|p\|^4}$
(solid blue, approaching $e_p \to 1$ as $\|p\| \to 0$) compared with the free
kinetic branch $t_p = \|p\|^2$ (dashed gray) and the momentum profile
$\|p\|^2 / \max(1, \|p\|)^3$ governing the uniform relative spread bound of
Theorem~\ref{thm:all-mode-rate} (dash-dotted orange). The bounding profile
vanishes both in the infrared plasmon regime ($O(\|p\|^2)$ as $\|p\| \to 0$)
and in the ultraviolet free-particle regime ($O(\|p\|^{-1})$ as
$\|p\| \to \infty$), peaking at the plasma crossover $\|p\| = 1$.
\textbf{(b)} Schematic (drawn on a compressed logarithmic frequency scale) of
the dyadic energy-block mechanism proving Theorem~\ref{thm:all-mode-rate}:
partitioning $[0, \infty)$ into blocks $e_p\kappa^6 \le \omega + e_p < e_p(2\kappa)^6$
(starting from $\omega = 0$ at $\kappa = 1$; dashed vertical line marks the
target center $e_p$ rather than an asserted discrete atom) and shrinking the
smoothing radius to $r_\kappa = (16 P v \kappa^2)^{-1}$ pairs short-range
transport and skew-divergence force cancellation with the $r_\kappa^7$
close-pair transport factor, yielding a summable $\kappa^{-2}$ geometric series
across all frequencies.}
\label{fig:plasmon}
\end{figure}

To cancel the singular short-range pair force inside~\eqref{eq:physical-res},
we introduce a transport correction combined with a skew-tensor divergence
having zero weak flux pairing; together they cancel the leading $1/r^2$
Coulomb force on isolated close pairs while requiring only $H^2$ regularity of
each eigenvector. Removing the inner smoothing radius at fixed box by dominated
convergence and estimating the remaining transport, spectator-interaction, and
periodic-image terms via Theorems~\ref{thm:hessian} and~\ref{thm:velocity}
together with the position-space crowding and annulus estimates of
Section~\ref{sec:position} produces two complementary concentration theorems.

\begin{theorem}[Uniform absolute concentration on bounded momentum bands]\label{thm:bounded-concentration}
For every $M \in \RR$ and every $\varepsilon > 0$, there exists a threshold
$D = D(M, \varepsilon)$ such that for every box $(\ell, N)$ with $\ell \ge 1$
and $d \ge D$, every complex canonical ground state $u$, every complete real
eigenfamily $S$, and every nonzero reciprocal vector
$p \in \Lambda_\ell^* \setminus \{0\}$ with $t_p = \|p\|^2 \le M$:
\begin{enumerate}
  \item $\nu_p$ is a Borel probability measure with
  $(\omega - e_p)^2 \in L^1(\nu_p)$;
  \item $\sigma_p^2 = \int_{\RR} (\omega - e_p)^2\,\dd\nu_p(\omega) < \varepsilon$;
  \item for every $\delta > 0$,
  $\nu_p(\{\omega : |\omega - e_p| \ge \delta\}) < \varepsilon / \delta^2$.
\end{enumerate}
In particular, along any sequence of boxes with $\ell_i \ge 1$,
$d_i \to \infty$, and nonzero modes $p_i \ne 0$ obeying $t_{p_i} \le K$
(including lowest-shell sequences $\|p_i\| = 2\pi/\ell_i \to 0$ as
$\ell_i \to \infty$), one has $\sigma_{p_i}^2 \to 0$.
\end{theorem}

The bounded-band proof yields an explicit error function of the auxiliary
parameters $(1/P, 1/d, R, t_p, \tau)$ that extends continuously to
$(1/P, 1/d, t_p) = (0, 0, 0)$ at fixed $R$ and $\tau > 0$ and leaves
$\tau(1 + t_p^2)$ as $R \downarrow 0$, so compactness of $[0, M]$ yields one
threshold $D(M, \varepsilon)$ uniform in both $\ell \ge 1$ and $t_p \in (0, M]$.

Extending concentration to \emph{all} nonzero wave vectors without an upper
ceiling $M$ requires adjusting the smoothing scale dynamically with excitation
energy (Figure~\ref{fig:plasmon}(b)). Setting $v = \max(1, \|p\|)$ and
$P = d^{1/7}$ (for $d \ge 1$), we partition $[0, \infty)$ into dyadic energy
blocks $e_p \kappa^6 \le \omega + e_p < e_p (2\kappa)^6$ ($\kappa = 2^m$,
$m \ge 0$; each block satisfies the upper bound $\omega \le e_p (2\kappa)^6$)
and select the block-dependent smoothing radius
$r_\kappa = (16 P v \kappa^2)^{-1}$. Two structural cancellations close the
geometric sum: opposite orientations of each transferred momentum cancel to
first order (including at the cutoff boundary), and the transport correction
vanishes unless the moving particle has a close neighbor within distance
$r_\kappa$, supplying seven powers of $r_\kappa$. On block $\kappa$, the
regular and force contributions scale against the squared lower edge while the
transport bound scales as $O(\kappa^{10})$ against the spectral denominator
factor $\kappa^{12}$. Summing $\sum_{m \ge 0} 2^{-2m}$ establishes our main
all-mode response theorem.

\begin{theorem}[All-mode relative spread rate and uniform plasmon concentration]\label{thm:all-mode-rate}
There exists an absolute constant $C > 0$ such that for every box $(\ell, N)$
with $\ell \ge 1$ and $d \ge 1$, every complex canonical ground state $u$,
every complete real eigenfamily $S$, and every nonzero reciprocal vector
$p \in \Lambda_\ell^* \setminus \{0\}$,
\begin{equation}\label{eq:all-mode-rate}
  \frac{1}{e_p^2} \int_{\RR} (\omega - e_p)^2\,\dd\nu_p(\omega)
    \le \frac{C \|p\|^2}{d^{2/7} \max(1, \|p\|)^3}.
\end{equation}
Consequently, for every $\varepsilon > 0$ there exists a single threshold
$D(\varepsilon) \ge 1$ such that simultaneously for every $\ell \ge 1$, every
$d \ge D(\varepsilon)$, every complex canonical ground state $u$, every
complete eigenfamily $S$, and every nonzero wave vector
$p \in \Lambda_\ell^* \setminus \{0\}$:
\begin{equation}\label{eq:rel-conc}
  \frac{\sigma_p^2}{e_p^2} < \varepsilon,
  \qquad
  \nu_p\bigl(\{\omega : |\omega - e_p| \ge \delta e_p\}\bigr)
    < \frac{\varepsilon}{\delta^2}
  \quad (\forall \delta > 0).
\end{equation}
\end{theorem}

Note that since $e_p^2 = 1 + \|p\|^4 \le 2\max(1, \|p\|)^4$,
inequality~\eqref{eq:all-mode-rate} also implies the explicit absolute spread
rate $\sigma_p^2 \le 2 C \|p\|^2 \max(1, \|p\|) / d^{2/7}$ for all
$\ell, d \ge 1$ and $p \ne 0$; in the long-wavelength regime $\|p\| \le 1$,
this decays as $O(\|p\|^2 / d^{2/7})$ as $\|p\| \to 0$ (Figure~\ref{fig:plasmon}(a)).
Earlier rigorous results established plasma-frequency dynamics for macroscopic
fluctuations under equilibrium screening hypotheses~\cite{BroidioiVerbeure1993}
and long-wavelength concentration of a symmetric frequency-weighted density
measure for short-distance-regularized fermionic jellium~\cite{CintioMorchio2009}.
Theorem~\ref{thm:all-mode-rate} establishes quantitative concentration directly
for the unregularized point-Coulomb Bose gas, uniformly in the periodic box
size $\ell \ge 1$ and across all nonzero reciprocal momenta. Whether a sharper
rate $O(\|p\|^2 / d)$ holds at fixed momentum remains open.

\section{Position-Space Large Deviations and Confined Trajectories}\label{sec:position}

We now assemble the position-space probability estimates for canonical complex
ground states $u$ represented by $F \in L^2((\TT^3)^N, \mHaar; \CC)$ (which
exists and satisfies $\int |F|^2\,\dd\mHaar = 1$ for every box $(\ell, N)$).
These bounds serve a dual role: the marginal, crowding, and annulus estimates
feed directly into the plasmon concentration proofs of Section~\ref{sec:plasmon},
while the simultaneous shortage, point-field oscillation, product-formula, and
confined-trajectory theorems form the engine that proves all-box BEC in
Section~\ref{sec:bec}. Throughout this section, for any measurable observable
$H : (\TT^3)^N \to \RR$ we write
$\mathbb{E}_F[H] = \int_{(\TT^3)^N} H(X) |F(X)|^2\,\dd\mHaar(X)$ and
$\Pr_F(A) = \int_A |F(X)|^2\,\dd\mHaar(X)$.

\subsection{Uniform $k$-particle marginals and crowding tails}\label{subsec:crowding}

For any center $z \in \TT^3$ and box side $\ell \ge 1$, let
$B_0(\ell) = \{y/\ell \bmod \ZZ^3 : y \in \RR^3,\ \|y\| \le 1/(8\pi)\} \subset \TT^3$
be the embedded closed physical ball of radius $1/(8\pi) < 1/2 \le \ell/2$,
and denote by
\begin{equation}\label{eq:ball-count}
  n_z(X) = \sum_{i=1}^N \mathbf{1}_{B_0(\ell)}(X_i - z)
\end{equation}
the number of particles in the ball of radius $1/(8\pi)$ centered at $z$.
Discretizing each edge of $\TT^3$ into $M_\ell = 128\lceil\ell\rceil$ equal
subdivisions yields the grid of centers
$z_j = (j_1/M_\ell, j_2/M_\ell, j_3/M_\ell) \in \TT^3$ indexed by
$j \in \{0, \dots, M_\ell - 1\}^3$. For radii $0 < \delta < R < \ell/2$, define
the per-configuration short-range annulus force square
\begin{equation}\label{eq:annulus-load}
  \mathcal{A}_{\delta, R}(X)
    = \sum_{i=1}^N \left(
        \frac{1}{d} \sum_{\substack{j=1 \\ j \ne i}}^N
          \frac{\mathbf{1}_{\delta < |X_i - X_j|_\ell \le R}}{|X_i - X_j|_\ell^2}
      \right)^2,
\end{equation}
with each summand defined to be $0$ at coincidence $|X_i - X_j|_\ell = 0$.

\begin{theorem}[Uniform $k$-particle marginals and crowding tails]\label{thm:marginals}
\begin{enumerate}
  \item \emph{(Marginal densities.)} There exists a function $C : \NN \to \RR$
  such that for every box $(\ell, N)$ with $\ell \ge 1$ and $d \ge 1$, every
  complex canonical ground state $u$ represented by $F$, every index subset
  $I \subset \{1, \dots, N\}$, and every measurable event $A \subset (\TT^3)^N$
  depending only on the coordinates $(X_i)_{i \in I}$,
  \begin{equation}\label{eq:marginal-bound}
    \Pr_F(A) \le C(|I|)\,\mHaar(A).
  \end{equation}
  \item \emph{(Single-ball and simultaneous grid crowding.)} There exist
  absolute constants $C_1, C_2 > 0$ such that for all $\ell \ge 1$, $d \ge 1$,
  every $F$ representing a complex canonical ground state, every $n \in \NN$,
  every $z \in \TT^3$, and every finite subset $s$ of the $M_\ell$-grid,
  \begin{equation}\label{eq:crowding-tails}
    \Pr_F\bigl(n_z \ge C_1 (d + n + 1)\bigr) \le 2^{-(2n + 4)},
    \qquad
    \Pr_F\Bigl(\sum_{j \in s} n_{z_j} \ge C_2\bigl(d(|s| + 1) + n + 1\bigr)\Bigr)
      \le 2^{-(2n + 4)}.
  \end{equation}
  \item \emph{(Quadratic-form cell bound.)} There exists an absolute constant
  $C_3 > 0$ such that for all $\ell, d \ge 1$, every subset $s$ of the
  $M_\ell$-grid, and every finite real-coefficient trigonometric polynomial
  $\Phi(X) = \sum_{q \in \mathcal{F}} c_q \prod_{i, a} \ee^{-2\pi\ii q_{i,a} X_{i,a}}$,
  \begin{equation}\label{eq:local-sq-form}
    \mathbb{E}_F\left[\left(\sum_{j \in s} n_{z_j}^2\right) |\Phi|^2\right]
      \le C_3 d \Bigl(\mathbb{E}_F\bigl[\|\nabla_\ell \Phi\|^2\bigr]
          + d |s|\,\mathbb{E}_F\bigl[|\Phi|^2\bigr]\Bigr),
  \end{equation}
  where $\|\nabla_\ell \Phi\|^2 = \ell^{-2}\sum_{i=1}^N \sum_{a=1}^3 |\partial_{X_{i,a}}\Phi|^2$
  is the physical gradient energy of $\Phi$ in unit-torus coordinates $X \in (\TT^3)^N$.
  \item \emph{(Short-range annulus force.)} There exist absolute constants
  $C_4, D_4 \ge 0$ such that for all $\ell, d \ge 1$ and all
  $0 < \delta < R < \ell/2$, $\mathcal{A}_{\delta, R}$ is integrable against
  $|F|^2\,\dd\mHaar$ and
  \begin{equation}\label{eq:annulus-bound}
    \mathbb{E}_F[\mathcal{A}_{\delta, R}]
      \le N \left(\frac{C_4 \cdot 4\pi(\delta^{-1} - R^{-1})}{d}
          + D_4 \bigl(4\pi(R - \delta)\bigr)^2\right).
  \end{equation}
\end{enumerate}
\end{theorem}

The crowding bounds~\eqref{eq:crowding-tails} are obtained from a simultaneous
variational charge inequality localized with a trigonometric partition of unity
whose probe functions have uniformly bounded logarithmic slopes; the grid
extension~\eqref{eq:local-sq-form} accounts explicitly for the derivative cost
of the finite trigonometric test.

\subsection{Simultaneous local shortages and point-field oscillations}\label{subsec:shortage-field}

Given a radius $R > 0$ and a finite collection $t \subset \TT^3$ of centers,
say that $t$ is \emph{$2R$-separated} if $|x - y|_\ell > 2R$ for all distinct
$x, y \in t$, and define the aggregate particle count in the balls of radius
$R$ around $t$ by
\begin{equation}\label{eq:agg-count}
  \mathcal{N}_R(t; X)
    = \sum_{z \in t} \sum_{i=1}^N \mathbf{1}_{|X_i - z|_\ell \le R}.
\end{equation}
For $L \ge 1$, say that $t$ has \emph{quadratic growth bound $L$} if
$\#\{z \in t : |x - z|_\ell \le r\} \le L r^2$ for every $x \in \TT^3$ and
every $r \ge 1$.

\begin{theorem}[Variational lower bound and exponential tail for local particle deficits]\label{thm:shortage}
There exist absolute constants $R \ge 40$ and $\alpha, C, c > 0$ such that for
every box $(\ell, N)$ with $\ell > 2R$ and $d \ge 1$, every complex canonical
ground state $u$ with energy $E_0 = \Eform_\ell^{\CC}(u)$, and every nonempty
$2R$-separated finite set $t \subset \TT^3$:
\begin{enumerate}
  \item For every labeled complex state $v$ with
  $\mathrm{Re}\,v, \mathrm{Im}\,v \in \Hdom(\ell)$ (without any bosonic
  symmetry hypothesis) represented by $A \in L^2((\TT^3)^N, \mHaar; \CC)$,
  \begin{equation}\label{eq:shortage-floor}
    \alpha d |t|\,\|v\|^2
      \le \Eform_\ell^{\CC}(v) - E_0 \|v\|^2 + C\,\mathbb{E}_A[\mathcal{N}_R(t)].
  \end{equation}
  \item For every $F$ representing $u$,
  \begin{equation}\label{eq:shortage-tail}
    \Pr_F\bigl(\mathcal{N}_R(t) \le c d |t|\bigr)
      \le \exp(-2 c d |t|).
  \end{equation}
\end{enumerate}
\end{theorem}

\noindent\textit{Proof sketch.}
Starting from an arbitrary labeled state $v$, move particles independently
conditional on the initial configuration with crowding-damped transition rates
selected uniformly before fixing the box or the center family $t$. Computing
the exact potential energy reduction for a radial displacement density
(including the neutralizing background) and replacing continuous averages by a
box-dependent finite spatial quadrature inside the trial state yields a
variational lower bound of order $\alpha d |t|$ whenever too few particles
occupy the balls around $t$. Removing the Fourier cutoff first yields the stronger variational lower bound
expressed in terms of a smooth lower approximation to $\mathcal{N}_R(t)$:
choosing smooth radial bumps $\mathrm{bump}_{i, z}(X) \in [0, 1]$ supported
inside $|X_i - z|_\ell \le R$ and setting
$U(X) = \sum_{i=1}^N \sum_{z \in t} \mathrm{bump}_{i, z}(X)^2 \le \mathcal{N}_R(t; X)$,
one obtains both
$\alpha d |t|\,\|v\|^2 \le \Eform_\ell^{\CC}(v) - E_0\|v\|^2 + C\,\mathbb{E}_A[U]$
and the physical gradient bound $\|\nabla_\ell U\|^2 \le K U$ for an
$R$-dependent constant $K > 0$. Relaxing $U \le \mathcal{N}_R(t)$ immediately
gives~\eqref{eq:shortage-floor}. To deduce~\eqref{eq:shortage-tail}, set
$c = \alpha / (2(C + K))$ and $r = 2 c d |t|$; testing the same stronger smooth
variational bound against $A = \ee^{r - U} F$ gives
$\mathbb{E}_F[(r - U)\ee^{2(r - U)}] \le 0$. By the elementary inequality
$\ee^{2x} \le 1 + 2x\ee^{2x}$, this implies
$\mathbb{E}_F[\ee^{2(r - U)}] \le 1$, and the event inclusion
$\{\mathcal{N}_R(t) \le c d |t|\} \subset \{2 U \le r\}$ yields the sharp lower
tail~\eqref{eq:shortage-tail}. \hfill$\square$

The second large-deviation pillar controls simultaneous fluctuations of the
actual point-charge electric potential
$\Phi_G(X; x) = d^{-1}\sum_{i=1}^N G(X_i - x)$ modulo constants on balls of
radius $T \ge 1$.

\begin{theorem}[Exponential tail for simultaneous point-field oscillations]\label{thm:field}
There exists an absolute constant $R \ge 40$ such that for every $T \ge 1$ and
$L \ge 1$, there exist constants $B > 0$, $D \ge 1$, and $c > 0$ (depending on
$T$ and $L$) with the following property. For every box $(\ell, N)$ with
$\ell > 6(T + R)$ and $d \ge D$, there exists $G \in L^2(\TT^3; \RR)$ with
Fourier coefficients $\hat{g}_\ell(q)/V$ such that for every complex canonical
ground state $u$ represented by $F$, every nonempty $2R$-separated finite set
$t \subset \TT^3$ of quadratic growth bound $L$, and every measurable event
$A \subset (\TT^3)^N$ on which
\begin{equation}\label{eq:field-bad}
  \inf_{a \in \RR}\,
    V \int_{|x - z|_\ell \le T}
      \left(\frac{1}{d}\sum_{i=1}^N G(X_i - x) - a\right)^2 \dd\mHaar(x)
    \ge B
  \qquad \forall X \in A,\ \forall z \in t,
\end{equation}
one has
\begin{equation}\label{eq:field-tail}
  \Pr_F(A) \le \exp(-c d |t|).
\end{equation}
\end{theorem}

Here the square-integrable $1/(4\pi r)$ singularity of nearby point charges is
controlled by weighted local counts, while the smooth remainder is estimated at
finitely many probe offsets around an occupied particle; summing third
differences controls the $L^2$ oscillation across the ball of radius $T$, and
quadratic growth of $t$ makes the mixed Coulomb-difference Dirichlet cost
summable simultaneously across all centers. Different centers $z \in t$ are
permitted to violate different local tests (crowding, shortage, or probe-net
increments).

\subsection{Short-time product formula and confined trajectories}\label{subsec:confined}

To connect single-time ground-state statistics to multi-time path transfers,
we first construct a fixed-box product formula of Trotter
type~\cite{Trotter1959} with the genuine unregularized point potential
$W_\ell[G]$.

\begin{theorem}[Short-time point-potential product formula]\label{thm:product}
For every box $(\ell, N)$ with $\ell > 2$, there exist $G \in L^2(\TT^3; \RR)$
with Fourier coefficients $\hat{g}_\ell(q)/V$ and a family of periodic heat
kernels $K_s : \TT^3 \to (0, \infty)$ ($s > 0$) such that:
\begin{enumerate}
  \item For every $s > 0$, $K_s$ is continuous, strictly positive, normalized
  ($\int_{\TT^3} K_s\,\dd\mHaar = 1$), has Fourier coefficients $\ee^{-s t_q}$
  for all $q \in \ZZ^3$, and satisfies the uniform Gaussian moment bound
  \begin{equation}\label{eq:heat-moment}
    \int_{\TT^3} K_s(z)\,\exp\left(\frac{|z|_\ell^2}{8s}\right)\dd\mHaar(z) \le 4.
  \end{equation}
  \item For every complex canonical ground state $u$ (with energy $E_0$)
  represented by $F$, and every $T > 0$ and $\varepsilon > 0$, defining the
  one-step operator
  \begin{equation}\label{eq:step-op}
    (P_s A)(X) = \ee^{s(E_0 - W_\ell[G](X))}
      \int_{(\TT^3)^N} A(Y)\left(\prod_{i=1}^N K_s(X_i - Y_i)\right)\dd\mHaar(Y),
  \end{equation}
  one has eventually as $s \downarrow 0$ that for every $n \in \NN$ with
  $n s \le T$, $P_s^n F \in L^2((\TT^3)^N, \mHaar; \CC)$ and
  \begin{equation}\label{eq:product-conv}
    \bigl\|P_s^n F - F\bigr\|_{L^2(\mHaar)} \le \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

To stabilize powers of the nonsymmetric step $P_s$ with the singular point
potential, one first replaces $W_\ell[G]$ by smooth lower approximations in the
form inequality, differentiates along weighted heat trajectories, and passes to
the limit; the first-order local error on $F$ vanishes identically by the
almost-everywhere point-charge eigen-equation (Theorem~\ref{thm:point-eq}) and
$H^2$ regularity.

Now fix a time horizon $\tau > 0$ and a dyadic subdivision depth $D \in \NN$,
setting $n_D = 2^D - 1$ interior time slices and time step $s_D = \tau / 2^D$.
On the path space $\Omega_D = ((\TT^3)^N)^{n_D + 2}$ endowed with the product
Haar measure $\nu_D = \mHaar^{\otimes(n_D + 2)}$, define the nonnegative
point-potential trajectory weight
\begin{equation}\label{eq:traj-weight}
\begin{aligned}
  w_D(X^{(0)}, \dots, X^{(n_D+1)})
    &= \left(\prod_{m=1}^{n_D} \ee^{s_D (E_0 - W_\ell[G](X^{(m)}))}\right) \\
    &\quad \times \left(\prod_{m=0}^{n_D} \prod_{i=1}^N K_{s_D}\bigl(X_i^{(m+1)} - X_i^{(m)}\bigr)\right)
      |F(X^{(0)})|\,|F(X^{(n_D+1)})|,
\end{aligned}
\end{equation}
and for any center $z \in \TT^3$ and radius $R > 0$, define the count of
\emph{confined trajectories} terminating within distance $R$ of $z$ and never
straying more than $1/4$ from their terminal position:
\begin{equation}\label{eq:confined-count}
  \mathcal{C}_{R, z}^{(D)}(X)
    = \sum_{i=1}^N \mathbf{1}\Bigl\{
        \bigl|X_i^{(n_D+1)} - z\bigr|_\ell \le R
        \ \text{and}\ 
        \max_{0 \le m \le n_D+1} \bigl|X_i^{(m)} - X_i^{(n_D+1)}\bigr|_\ell \le \tfrac{1}{4}
      \Bigr\}.
\end{equation}

\begin{theorem}[Normalization and exponential shortage of confined trajectories]\label{thm:confined}
For every quadratic growth parameter $L \ge 1$, there exist constants
$R \ge 40$, $a > 0$, $c > 0$, $T > 0$, and $d_0 \ge 1$ (depending only on $L$)
such that for every box $(\ell, N)$ with $\ell > 6R$ and $d \ge d_0$, there
exist a neutralized Green function $G \in L^2(\TT^3; \RR)$ and positive
normalized heat kernels $K_s$ (with Fourier coefficients $\hat{g}_\ell(q)/V$
and $\ee^{-s t_q}$ respectively) satisfying the following for every complex
canonical ground state $u$ represented by $F$ and every $\tau \in (0, T]$:
\begin{enumerate}
  \item For every $D \in \NN$, $w_D$ is $\nu_D$-integrable, and
  \begin{equation}\label{eq:path-mass}
    \lim_{D \to \infty} \int_{\Omega_D} w_D\,\dd\nu_D = 1.
  \end{equation}
  \item For every nonempty $2R$-separated finite set $t \subset \TT^3$ of
  quadratic growth bound $L$, there exists a depth threshold $D_0$ (which may
  depend on the box, $t$, and $\tau$) such that for all $D \ge D_0$ and every
  measurable event $S \subset \Omega_D$ on which
  $\mathcal{C}_{R, z}^{(D)}(X) \le a d$ holds for every $z \in t$,
  \begin{equation}\label{eq:confined-tail}
    \int_S w_D\,\dd\nu_D \le \exp(-c d |t|).
  \end{equation}
\end{enumerate}
\end{theorem}

To prove~\eqref{eq:confined-tail}, a particle whose trajectory leaves the
$1/4$-ball around its endpoint is detected on some dyadic subinterval by
twelve directional circular tests. Combining the shortage and field tests
(Theorems~\ref{thm:shortage} and~\ref{thm:field}) with geometric dyadic
excursion estimates reduces the endpoint weights to a local particle-count
moment with rates independent of volume, after which the spatial grid and
collision cap are removed at fixed time mesh and~\eqref{eq:path-mass} follows
from Theorem~\ref{thm:product}.

\section{Uniform Bose--Einstein Condensation and Exact Depletion}\label{sec:bec}

We now close the infrared occupation estimate uniformly over all boxes
$\ell \ge 1$ and establish our headline condensation and depletion theorems.

\subsection{Deterministic three-line slab detection}\label{subsec:slab}

The first step decouples infrared momentum occupations from the box side $\ell$
without invoking the Poincar\'e inequality. On an integer subdivision grid of
size $n \ge 96$, set $m_0(n) = \lfloor (n + 3)/4 \rfloor$ and define the
slab-translation cost of a nonnegative momentum distribution $f : \ZZ^3 \to [0, \infty)$
on a finite set $s \subset \ZZ^3$ along axis $i \in \{0, 1, 2\}$ and offset
$r \in \NN$ by
\begin{equation}\label{eq:slab-cost}
  \Sigma_n(f, s; i, r)
    = \sum_{k \in s} f(k)\left(
        1 - \cos\left(\frac{2\pi}{n}\bigl(k_i r + k_0 m_0(n)\bigr)\right)
      \right).
\end{equation}

\begin{theorem}[Uniform three-line slab detection]\label{thm:slab}
Let $n \ge 96$ be an integer, $s \subset \ZZ^3$ a finite set, and
$f : \ZZ^3 \to [0, \infty)$ on $s$. Assume that every $k \in s$ has at least
one coordinate $i \in \{0, 1, 2\}$ satisfying $k_i \ne 0$ and $|k_i| < n$. If
there exists $C \in \RR$ such that
\begin{equation}\label{eq:slab-hyp}
  \Sigma_n(f, s; i, r) \le C
  \qquad \forall i \in \{0, 1, 2\},\ \forall r \in \NN \text{ with } r \le \lfloor n/24 \rfloor,
\end{equation}
then
\begin{equation}\label{eq:slab-concl}
  \sum_{k \in s} f(k) \le 12288\,C.
\end{equation}
\end{theorem}

\noindent\textit{Proof sketch.}
Using the trigonometric inequality
$1 - \cos(x - y) \le 2((1 - \cos x) + (1 - \cos y))$, comparing offset $r$
with $r = 0$ removes the base shift $k_0 m_0(n)$ and gives
$\sum_{k \in s} f(k)(1 - \cos(2\pi k_i r / n)) \le 4 C$ for all
$r \le \lfloor n/24 \rfloor$. Applying the same doubling inequality five times
multiplies the range by $2^5 = 32$ and the constant by $4^5 = 1024$; since
$n \ge 96$ implies $32\lfloor n/24 \rfloor \ge n$, every $r \in \{0, \dots, n - 1\}$
satisfies the bound $4096 C$. For any $k \in s$ with $0 < |k_i| < n$,
orthogonality of roots of unity gives $\sum_{r=0}^{n-1}(1 - \cos(2\pi k_i r/n)) = n$.
Summing over the three axes $i \in \{0, 1, 2\}$ and dividing by $n$ yields
$\sum_{k \in s} f(k) \le 3 \cdot 4096 C = 12288 C$. \hfill$\square$

The force of Theorem~\ref{thm:slab} is that the prefactor $12288$ depends on
neither the box side $\ell$ nor the cardinality of $s$, and every tested offset
$(m_0(n), 0, 0) + r e_i$ has first coordinate in $[n/4, n/3]$ and transverse
coordinates in $[-n/10, n/10]$. Combining Theorem~\ref{thm:slab} with the
intermediate kinetic inequality~\eqref{eq:kin-inter} and the one-sided lower
bound of Theorem~\ref{thm:mesoscopic}(2) reduces all-box depletion and weighted
$\ell^1$ occupation convergence completely to establishing \emph{uniform
infrared tightness} for the \emph{nonzero} modes: for every $\varepsilon > 0$,
there exists $u > 0$ such that eventually along the high-density filter,
\begin{equation}\label{eq:ir-tight}
  \sum_{k \in s} N_k \le V \varepsilon
  \qquad \text{for every finite } s \subset \{k \in \ZZ^3 : 0 < t_k < u^2\}
\end{equation}
(excluding the condensate mode $k = 0$, which carries macroscopic occupation
$N_0 = N q_0$). Quantitatively, this follows from a one-particle window transfer
bound: given $\varepsilon > 0$, set $\delta = \varepsilon / 24576$ and fix a
physical window radius $W \ge 1$ with infrared cutoff $u = (2W)^{-1}$. Whenever
$\ell \ge W$, choosing an integer grid $n \ge 96$ with $\ell \le W n$ and a
probability measure $\mu$ on $\TT^3$ supported on $|z|_\ell \le W$ ensures that
every nonzero mode with $0 < t_k < u^2$ obeys $|\hat{\mu}(k)| \ge 1/2$ and
$0 < |k_i| < n$ for some coordinate $i$; pairing a uniform window-transfer
bound of size $V\delta$ across all slab offsets $r \le \lfloor n/24 \rfloor$
with the factor $12288$ of Theorem~\ref{thm:slab} yields
$\sum_{k \in s} N_k \le 24576 V\delta = V\varepsilon$. When $\ell < W$, the
lowest nonzero shell already satisfies $2\pi / \ell > (2W)^{-1} = u$, so the
punctured set $\{k \in \ZZ^3 : 0 < t_k < u^2\}$ is empty and~\eqref{eq:ir-tight}
holds vacuously. Uniform infrared tightness yields an upper bound on
$d(1 - q_0) - B(\ell)$, which then feeds noncircularly back
into~\eqref{eq:kin-inter} and Theorem~\ref{thm:mesoscopic}(2) to close both
$|d(1 - q_0) - B(\ell)| \to 0$ and $\Ddist_\ell \to 0$.

\subsection{Confined-trajectory slab transfers and removal of the volume ceiling}\label{subsec:slab-transfer}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[xshift=0cm, yshift=0cm]
    \def\xmax{3.0}
    \def\ymax{9.0}
    \def\sx{1.85} 
    \def\sy{0.555} 
    \def\yD{2.60}  

    \fill[plasmafill] (0, {\yD*\sy}) rectangle ({\xmax*\sx}, {\ymax*\sy});

    \draw[midgray, dashed, line width=0.9pt]
      (0, 0) -- ({3.0*\sx}, {6.0*\sy});

    \draw[purpleink, dashdotted, line width=1.05pt]
      (0, 0) -- ({3.0*\sx}, {8.0*\sy});

    \draw[accentink, dotted, line width=1.2pt]
      plot[smooth] coordinates {
        (0.0, 0.0)
        (0.185, 1.1666*\sy)
        (0.370, 1.9372*\sy)
        (0.555, 2.6516*\sy)
        (0.740, 3.3389*\sy)
        (0.925, 4.0100*\sy)
        (1.110, 4.6702*\sy)
        (1.295, 5.3224*\sy)
        (1.480, 5.9686*\sy)
        (1.665, 6.6101*\sy)
        (1.850, 7.2477*\sy)
        (2.035, 7.8822*\sy)
        (2.220, 8.5140*\sy)
        (2.362, 9.0000*\sy)
      };

    \draw[plasmaink, solid, line width=1.35pt]
      (0, {\yD*\sy}) -- ({\xmax*\sx}, {\yD*\sy});
    \fill[plasmaink] (0, {\yD*\sy}) circle (1.9pt);

    \draw[black, line width=0.7pt] (0,0) rectangle ({\xmax*\sx}, {\ymax*\sy});

    \foreach \x in {0, 1, 2, 3} {
      \draw[black, line width=0.6pt] ({\x*\sx}, 0) -- ({\x*\sx}, 0.13);
      \draw[black, line width=0.6pt] ({\x*\sx}, {\ymax*\sy}) -- ({\x*\sx}, {\ymax*\sy - 0.13});
      \node[below=3pt] at ({\x*\sx}, 0) {\scriptsize $\x$};
    }
    \foreach \x in {0.5, 1.5, 2.5} {
      \draw[black, line width=0.45pt] ({\x*\sx}, 0) -- ({\x*\sx}, 0.075);
      \draw[black, line width=0.45pt] ({\x*\sx}, {\ymax*\sy}) -- ({\x*\sx}, {\ymax*\sy - 0.075});
    }
    \foreach \y in {0, 2, 4, 6, 8} {
      \draw[black, line width=0.6pt] (0, {\y*\sy}) -- (0.13, {\y*\sy});
      \draw[black, line width=0.6pt] ({\xmax*\sx}, {\y*\sy}) -- ({\xmax*\sx - 0.13}, {\y*\sy});
      \node[left=3pt] at (0, {\y*\sy}) {\scriptsize $\y$};
    }
    \foreach \y in {1, 3, 5, 7} {
      \draw[black, line width=0.45pt] (0, {\y*\sy}) -- (0.075, {\y*\sy});
      \draw[black, line width=0.45pt] ({\xmax*\sx}, {\y*\sy}) -- ({\xmax*\sx - 0.075}, {\y*\sy});
    }

    \node[anchor=north west] at (0.16, {\ymax*\sy - 0.14}) {\textbf{(a)}};

    \node[anchor=center, plasmaink, align=center] at ({2.02*\sx}, {7.65*\sy})
      {\scriptsize\textbf{All-box BEC}\\[-1pt]\scriptsize\textbf{\& plasmon}\\[-1pt]\scriptsize $\ell \ge 1,\ d \ge D$};
    \node[anchor=south east, plasmaink] at ({2.92*\sx}, {(\yD + 0.12)*\sy}) {\scriptsize $d = D$};

    \draw[accentink, dotted, line width=1.2pt] ({1.42*\sx}, {1.95*\sy}) -- ({1.72*\sx}, {1.95*\sy});
    \node[anchor=west, inner sep=1pt] at ({1.76*\sx}, {1.95*\sy}) {\scriptsize $d/\!(1\!+\!\ln d) = \ell^6$};

    \draw[purpleink, dashdotted, line width=1.05pt] ({1.42*\sx}, {1.25*\sy}) -- ({1.72*\sx}, {1.25*\sy});
    \node[anchor=west, inner sep=1pt] at ({1.76*\sx}, {1.25*\sy}) {\scriptsize $d = \ell^{8/3}$};

    \draw[midgray, dashed, line width=0.9pt] ({1.42*\sx}, {0.55*\sy}) -- ({1.72*\sx}, {0.55*\sy});
    \node[anchor=west, inner sep=1pt] at ({1.76*\sx}, {0.55*\sy}) {\scriptsize $d = \ell^{2}$};

    \node[below=14pt] at ({1.5*\sx}, 0) {$\log_{10}\ell$};
    \node[rotate=90, anchor=south] at (-0.64, {4.5*\sy}) {$\log_{10} d$};
  \end{scope}

  \begin{scope}[xshift=7.10cm, yshift=0.10cm]
    \node[anchor=north west] at (-0.25, 4.95) {\textbf{(b)}};

    \fill[plasmafill] (0.28, 1.15) -- (1.08, 1.85) -- (1.08, 3.80) -- (0.28, 3.10) -- cycle;
    \draw[plasmaink, line width=0.95pt] (0.28, 1.15) -- (1.08, 1.85) -- (1.08, 3.80) -- (0.28, 3.10) -- cycle;

    \fill[plasmafill] (5.26, 1.15) -- (6.06, 1.85) -- (6.06, 3.80) -- (5.26, 3.10) -- cycle;
    \draw[plasmaink, line width=0.95pt] (5.26, 1.15) -- (6.06, 1.85) -- (6.06, 3.80) -- (5.26, 3.10) -- cycle;

    \foreach \ix in {0, 1, 2} {
      \foreach \iy in {0, 1, 2} {
        \fill[plasmaink] ({0.45 + 0.23*\ix}, {1.56 + 0.20*\ix + 0.54*\iy}) circle (1.3pt);
        \fill[plasmaink] ({5.43 + 0.23*\ix}, {1.56 + 0.20*\ix + 0.54*\iy}) circle (1.3pt);
      }
    }

    \fill[accentfill] (3.17, 2.56) circle (0.56cm);
    \draw[accentink, dashed, line width=0.85pt] (3.17, 2.56) circle (0.56cm);
    \node[accentink, align=center] at (3.17, 2.56) {\scriptsize depleted\\[-2pt]\scriptsize zone};

    \draw[->, plasmaink, line width=1.15pt, >=Stealth]
      (0.68, 2.34) .. controls (2.00, 3.70) and (4.34, 3.70) .. (5.66, 2.34);
    \draw[->, purpleink, dashdotted, line width=1.0pt, >=Stealth]
      (0.91, 1.98) .. controls (2.22, 1.44) and (4.12, 1.44) .. (5.43, 1.98);

    \draw[plasmaink, line width=0.55pt] (2.02, 3.22) circle (0.16cm);
    \draw[plasmaink, line width=0.55pt] (3.17, 3.36) circle (0.16cm);
    \draw[plasmaink, line width=0.55pt] (4.32, 3.22) circle (0.16cm);
    \fill[plasmaink] (2.02, 3.22) circle (1.3pt);
    \fill[plasmaink] (3.17, 3.36) circle (1.3pt);
    \fill[plasmaink] (4.32, 3.22) circle (1.3pt);

    \draw[<->, black, line width=0.75pt, >=Stealth] (0.68, 0.88) -- (5.66, 0.88);
    \node[below=2pt] at (3.17, 0.88) {\scriptsize 1st-coord.\ slab shift $\in [\ell/4, \ell/3]$};

    \node[above=3pt, plasmaink] at (1.02, 3.82) {\scriptsize array $A$ ($4^k \!\times\! 4^k$)};
    \node[above=3pt, plasmaink] at (5.66, 3.82) {\scriptsize array $B$};
    \node[anchor=south, plasmaink] at (3.17, 3.58) {\scriptsize confined path chain};
    \node[anchor=north, purpleink] at (3.17, 1.54) {\scriptsize paired route (low avg.\ overlap)};

    \node[anchor=west] at (0.15, 0.08) {\scriptsize Smoothed-count variance bounded via $S(p)$ (Parseval)};
  \end{scope}
\end{tikzpicture}
\caption{Removal of the volume ceiling for BEC and depletion.
\textbf{(a)} Parameter diagram in $(\log_{10}\ell, \log_{10} d)$ contrasting
the asymptotic scaling curves of the preliminary Poincar\'e bound
$d = \ell^2$ (dashed gray, Theorem~\ref{thm:bootstrap}), the mesoscopic range
$d = \ell^{8/3}$ (dash-dotted purple; with $P = d^{1/4}$, the finite condition
of Theorem~\ref{thm:mesoscopic} is $d \ge (\max(1, 4H)\ell^2)^{4/3}$), and the
earlier single-mode window bound $d/(1 + \log d) = \ell^6$ (dotted orange,
eq.~\eqref{eq:window-rate}) against the unconditional all-box regime
$\ell \ge 1$, $d \ge D$ (shaded light blue, Theorem~\ref{thm:all-box-bec}; the
level $\log_{10} D = 2.60$ is illustrative only, since $D$ is existential, and
the low-density region $d < D$ remains unshaded; the all-mode plasmon spread
rate of Theorem~\ref{thm:all-mode-rate} holds already for all $\ell, d \ge 1$).
\textbf{(b)} Confined-trajectory transfer between two parallel square arrays
of discrete site width $4^k$ (yielding a physical window radius $W$ after
rescaling onto the fine grid) separated by a first-coordinate slab shift in
$[\ell/4, \ell/3]$: chains of confined short trajectories relay a tagged
particle across arbitrary box separations while routing around depleted or
high-oscillation regions via periodic Lipschitz detours whose average paired
overlap vanishes as $4^k$ grows, independently of $\ell$.}
\label{fig:bec}
\end{figure}

To prove uniform infrared tightness for every box $\ell \ge 1$ as
$d \to \infty$, we verify the hypotheses of Theorem~\ref{thm:slab} on an
averaged one-particle window test (Figure~\ref{fig:bec}(b)):
\begin{enumerate}
  \item \emph{Short-time discretization and collision cap.} Fix a
  volume-independent time horizon $\tau > 0$ and cut off the point potential
  at short pair separations. At fixed time mesh and cutoff, pass to a fine
  spatial grid on which the endpoint norm and finitely many trajectory
  estimates hold simultaneously (with grid convergence rates allowed to depend
  on the finite box).
  \item \emph{Parallel square-array transfers with periodic detours.}
  Transfer one tagged particle between two parallel square arrays of discrete
  transverse width $4^k$ (corresponding to physical window radius $W$ after
  grid rescaling) separated by a slab offset of Theorem~\ref{thm:slab}. Along
  each lane, chains of confined short trajectories from
  Theorem~\ref{thm:confined} advance the particle while bypassing depleted or
  high-field regions via periodic Lipschitz detours (combinatorially adapted
  from separated-subset detour constructions). Summing the joint exponential
  tails over single routes and route pairs bounds the average paired overlap
  and second-moment intersection contribution by a quantity that vanishes as
  $4^k$ grows, completely independently of the inter-array separation.
  \item \emph{Population caps via Parseval and local dissipation.} A common
  particle-number cap on both array faces controls the transfer operators. The
  error outside this cap is bounded using a smoother outer profile whose
  centered count variance is expressed, by Parseval's identity in the common
  translation variable, directly in terms of the static structure factor
  controlled in Theorem~\ref{thm:foldy}(3); the large array area suppresses
  the single-particle contribution, while local step costs obey uniform
  dissipation bounds on the state at the final time slice.
  \item \emph{Common grid and stabilization.} For any target accuracy
  $\varepsilon > 0$, we set $\delta = \varepsilon / 24576$, fix the time
  horizon $\tau$, discrete array width $4^k$, and resulting physical window
  radius $W \ge 1$ first, and then obtain independent thresholds on density
  $d$ and side length $\ell$. A single spatial grid divisible by the coarse
  mesh serves all detecting displacements simultaneously, identifying the
  discrete array comparison with the translated atomic probability window $\mu$
  supported on $|z|_\ell \le W$, and replacing the state at the final time
  slice by the true canonical ground state incurs an error independent of the
  window. Applying Theorem~\ref{thm:slab} as in~\eqref{eq:ir-tight} yields
  uniform infrared tightness on $\{k \in \ZZ^3 : 0 < t_k < (2W)^{-2}\}$.
\end{enumerate}

\subsection{Main condensation and depletion theorems}\label{subsec:bec-main}

Combining the confined-trajectory window estimate with Theorem~\ref{thm:slab},
the one-sided lower bound of Theorem~\ref{thm:mesoscopic}(2), the continuum
Bogoliubov limit of Theorem~\ref{thm:bog-continuum}(2), and the atomic-units
identity~\eqref{eq:atomic-conv} yields our main condensation and depletion
results.

\begin{theorem}[All-box uniform BEC and uniform Bogoliubov depletion]\label{thm:all-box-bec}
Recall $\cdep = \Gamma(1/4)^2 / (96\pi^{5/2})$ and
$B(\ell) = V^{-1}\sum_{k \ne 0} h_k$.
\begin{enumerate}
  \item \emph{(Uniform condensation.)} There exists a single density threshold
  $D \ge 1$ such that for every box $(\ell, N)$ with $\ell \ge 1$ and
  $d \ge D$, and every complex canonical ground state $u$,
  \begin{equation}\label{eq:uniform-bec}
    0 \le 1 - q_0(u) \le \frac{972\cdep + 1}{d}.
  \end{equation}
  In particular, $q_0(u_i) \to 1$ along every sequence of boxes with
  $\ell_i \ge 1$ and $d_i \to \infty$.
  \item \emph{(Uniform finite-box depletion and weighted occupation convergence.)}
  For every $\varepsilon > 0$, there exists a single density threshold
  $D(\varepsilon) \ge 1$ such that for every box $(\ell, N)$ with $\ell \ge 1$
  and $d \ge D(\varepsilon)$, and every complex canonical ground state $u$,
  \begin{equation}\label{eq:uniform-depletion}
    \bigl|d(1 - q_0(u)) - B(\ell)\bigr| < \varepsilon
    \qquad \text{and} \qquad
    \Ddist_\ell(u) = \frac{1}{V} \sum_{k \ne 0} (1 + t_k)\,|N_k(u) - h_k| < \varepsilon.
  \end{equation}
  Equivalently, both $d_i(1 - q_0(u_i)) - B(\ell_i)$ and
  $\Ddist_{\ell_i}(u_i)$ converge to $0$ along any filter with $\ell_i \ge 1$
  and $d_i \to \infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Bogoliubov depletion coefficient]\label{thm:exact-depletion}
Let $u_i$ be complex canonical ground states in boxes $(\ell_i, N_i)$.
\begin{enumerate}
  \item \emph{(Plasma units.)} Along any filter with
  $\ell_i \to \infty$ and $d_i \to \infty$ at \emph{arbitrary} relative rates,
  \begin{equation}\label{eq:plasma-depletion}
    \lim_i d_i\bigl(1 - q_0(u_i)\bigr)
      = \cdep = \frac{\Gamma(1/4)^2}{96\pi^{5/2}}
      \approx 0.0078273767.
  \end{equation}
  \item \emph{(Atomic units.)} Let $\rho_i, r_{s, i}, k_i > 0$ satisfy
  $d_i = k_i / (16\pi)$, $k_i^4 = 16\pi\rho_i$, and
  $\frac{4\pi}{3}\rho_i r_{s, i}^3 = 1$. Along any filter with
  $\ell_i \to \infty$ and $r_{s, i} \downarrow 0$ at arbitrary relative rates,
  \begin{equation}\label{eq:atomic-depletion}
  \begin{aligned}
    \lim_i \frac{1 - q_0(u_i)}{r_{s, i}^{3/4}}
      &= \cat := \kap \cdep
       = (16\pi)^{3/4}\left(\frac{4\pi}{3}\right)^{1/4}
         \frac{\Gamma(1/4)^2}{96\pi^{5/2}} \\
      &= \frac{\sqrt{2}\,\Gamma(1/4)^2}{12 \cdot 3^{1/4}\pi^{3/2}}
       \approx 0.2113930862.
  \end{aligned}
  \end{equation}
\end{enumerate}
\end{theorem}

Independent 24-digit rational interval arithmetic (without special-function
libraries) certifies
\[
  \cdep \in [0.007827376702727518608624,\, 0.007827376702727518608625],
\]
\[
  \cat = \kap\cdep \in [0.211393086168880858691892,\, 0.211393086168880858691893],
\]
confirming to all four quoted decimal places Foldy's~\cite{Foldy1961}
$0.2114\,r_s^{3/4}$ prediction (higher-order contributions to the depletion
were subsequently investigated by Schick and Wu~\cite{SchickWu1969}). Notice
that in Theorem~\ref{thm:all-box-bec}(1),
the numerical factor $972\cdep + 1 \approx 8.608$ arises directly from combining
the uniform discrete envelope $B(\ell) \le 972\cdep$
(Theorem~\ref{thm:bog-continuum}(1)) with~\eqref{eq:uniform-depletion} at
$\varepsilon = 1$, while the density threshold $D$ is existential and makes no
claim to a sharp transition value.

\section{Physical Discussion and Open Problems}\label{sec:discussion}

\subsection{Comparison with neutral Bose gases and the Lieb--Solovej program}\label{subsec:comparison}

The results of Sections~\ref{sec:model}--\ref{sec:bec} complete a structural
picture of high-density bosonic jellium that contrasts sharply with short-range
dilute Bose gases. In a three-dimensional dilute gas with scattering length
$a > 0$, the Bogoliubov dispersion $\sqrt{c_s^2 \|p\|^2 + \|p\|^4}$ is
gapless and linear at small momentum, producing an infrared depletion tail
$\propto \|p\|^{-1}$ that is integrable against the three-dimensional
phase-space measure $p^2\,\dd p$. Rigorous condensation results for dilute Bose
gases have been extended well beyond the Gross--Pitaevskii box
scale~\cite{LiebSeiringerSolovejYngvason2005,ChongLiangNam2026}, yet they still
couple box growth to dilution, and proving BEC in the unrestricted
fixed-density thermodynamic limit of the dilute gas remains a foremost open
problem~\cite{FournaisSolovej2020,FournaisSolovej2023}. In the
three-dimensional Coulomb Bose gas, by contrast, the long-range $1/r$ repulsion
replaces the acoustic phonon cone with a finite plasma gap
$e_p = \sqrt{1 + \|p\|^4} \ge 1$ at $p \to 0$ (unlike homogeneous models with
an imposed one-particle spectral gap~\cite{LauwersVerbeureZagrebnov2003}, here
the gap appears in the collective longitudinal density response while dark
excitations are not excluded). Although the Bogoliubov reference structure
factor vanishes quadratically as $S_{\mathrm{Bog}}(p) = t_p / e_p \sim \|p\|^2$
(reflecting macroscopic Coulomb screening~\cite{Martin1988};
Theorem~\ref{thm:foldy}(3) rigorously controls the Coulomb-weighted average
distance $V^{-1}\sum_{k \ne 0} t_k^{-1}|S_\psi(k) - t_k/e_k| \to 0$, whereas
pointwise two-sided asymptotics for $S_\psi(p)$ along lowest-shell sequences
are not claimed here), the Bogoliubov occupation diverges as
$h_p \sim (4\|p\|^2)^{-1}$~\cite{NishiyamaWatanabe1979}, which still integrates
cleanly against $p^2\,\dd p$ in three dimensions to
$\cdep = \Gamma(1/4)^2/(96\pi^{5/2})$ while driving infrared fluctuations in
two dimensions with logarithmic Coulomb repulsion that preclude conventional
condensation under long-wavelength plasmon
dominance~\cite{MagroCeperley1994,PitaevskiiStringari1991}.

On the mathematical side, Lieb and Solovej~\cite{LiebSolovej2001} proved
Foldy's leading ground-state energy lower bound by localizing the system into
Neumann boxes of mesoscopic scale and controlling pair excitations on those
boxes, while Solovej~\cite{Solovej2006} established the matching upper bound
using Dirichlet trial states. Our work takes a distinct route tailored to
global observables that cannot be recovered from local energy localization
alone: working directly on the full periodic cube $\Lambda_\ell$ with the
genuine unregularized point Coulomb potential, we pair volume-uniform discrete
Foldy bounds (Section~\ref{sec:foldy}) with microscopic position-space large
deviations (Section~\ref{sec:position}) and confined-trajectory slab transfers
(Section~\ref{sec:bec}) to prove BEC, $(1 + \|p\|^2)$-weighted $\ell^1$
occupation convergence per unit volume, and exact depletion across arbitrary
box sizes $\ell \ge 1$ with no upper restriction linking $\ell$ to $d$.
Notably, Theorem~\ref{thm:exact-depletion} establishes the exact coefficient
$\cdep = \Gamma(1/4)^2/(96\pi^{5/2})$ in every joint limit $\ell, d \to \infty$
at arbitrary relative rates as well as in the iterated limit obtained by taking
$d \to \infty$ first (since $d(1 - q_0) \to B(\ell)$ at each fixed $\ell \ge 1$
and $B(\ell) \to \cdep$ as $\ell \to \infty$). In the reverse order, without
assuming existence of the fixed-density thermodynamic limit of $q_0$, the
uniformity of Theorem~\ref{thm:all-box-bec}(2) over $\ell \ge 1$ still forces
both $\liminf_{\ell \to \infty} d(1 - q_0)$ and
$\limsup_{\ell \to \infty} d(1 - q_0)$ to converge to $\cdep$ as $d \to \infty$.

\subsection{Dynamical structure factor and physical realizations}\label{subsec:physics}

In condensed-matter and plasma physics~\cite{PinesNozieres1966}, inelastic
scattering in the Born approximation directly probes the longitudinal dynamical
structure factor $S(p, \omega)$~\cite{VanHove1954} (our measure $\mu_p$; see
also microscopic variational studies of $S(p, \omega)$ in the charged boson
fluid~\cite{Apaja1997}). Theorem~\ref{thm:all-mode-rate} establishes that in the high-density limit the
$f$-sum probability weight $\dd\nu_p(\omega) = (\omega/t_p)\,\dd\mu_p(\omega)$
obeys uniform \emph{relative} concentration around the single curve
$\omega = e_p = \sqrt{1 + \|p\|^4}$ across \emph{all} nonzero wave vectors
simultaneously (and uniform \emph{absolute} concentration on every bounded
momentum band by Theorem~\ref{thm:bounded-concentration}). Here
$\sigma_p^2 = \mathrm{Var}_{\nu_p}(\omega) + (\mathbb{E}_{\nu_p}[\omega] - e_p)^2$
measures the squared root-mean-square deviation around $e_p$, combining both
the intrinsic spectral variance and any mean frequency shift:
\begin{itemize}
  \item At long wavelengths ($\|p\| \ll 1$), $\nu_p$ concentrates absolutely
  around the plasma frequency $e_p \to 1$ with $\sigma_p^2 = O(\|p\|^2 / d^{2/7})$.
  Plasmon dispersion and damping in the charged Bose gas have been studied
  within the random-phase approximation~\cite{HoreFrankel1975}; our theorem
  controls the root-mean-square spectral spread $\sigma_p$ rather than
  determining a single pole, quasiparticle lifetime, or full-width-at-half-maximum
  linewidth.
  \item At intermediate momenta ($\|p\| \sim 1$), the dispersion crosses over
  smoothly from collective plasma oscillation to single-particle recoil while
  retaining uniform absolute concentration $\sigma_p^2 = O(d^{-2/7})$.
  \item At high momenta ($\|p\| \gg 1$), the \emph{relative} squared spread
  $\sigma_p^2 / e_p^2 = O(d^{-2/7} \|p\|^{-1})$ shrinks even faster than
  $d^{-2/7}$, matching the impulse-approximation free-recoil peak
  $\omega \approx \|p\|^2$ (while the unrescaled absolute bound grows as
  $O(\|p\|^3 / d^{2/7})$).
\end{itemize}
In diffusion Monte Carlo simulations of the three-dimensional charged boson
fluid~\cite{MoroniContiTosi1996}, the condensate fraction reaches roughly
$83\%$ at $r_s = 1$ (comparable to the illustrative leading-order value
$1 - 0.2114 \approx 0.789$) and drops below $1\%$ at $r_s = 160$, near the
estimated bosonic Wigner crystallization threshold
$r_s = 160 \pm 10$~\cite{CeperleyAlder1980}. In astrophysics, condensation of
${}^4\mathrm{He}$ nuclei has been proposed in dense helium white
dwarfs~\cite{GabadadzeRosen2008}, although electron polarization modifies the
collective spectrum relative to the rigid-background jellium
model~\cite{BedaqueBerkowitzCherman2012} and crystallization may preempt
condensation at realistic stellar densities~\cite{BedaqueBerkowitzSen2014}.

\subsection{Open problems}\label{subsec:open}

Several natural quantitative and structural questions remain open beyond the
present theorems:
\begin{enumerate}
  \item \emph{Sharp density exponent for the plasmon spectral spread.}
  Theorem~\ref{thm:all-mode-rate} proves
  $\sigma_p^2 / e_p^2 \le C \|p\|^2 / (d^{2/7}\max(1, \|p\|)^3)$. Higher-order
  perturbative corrections to the excitation spectrum have been computed in the
  physics literature~\cite{MaWoo1967,WooMa1967}, and it is a natural conjecture
  whether a sharper scaling such as $\sigma_p^2 = O(\|p\|^2 / d)$ holds at
  fixed momentum (corresponding to a root-mean-square spread of order
  $d^{-1/2} \propto r_s^{3/8}$ rather than $d^{-1/7}$). Narrowing the gap
  between $d^{-2/7}$ and $d^{-1}$, as well as establishing the detailed
  spectral line shape and damping rate, remains open.
  \item \emph{Full excitation spectrum and dark states.} As noted in
  Remark~\ref{rem:dark-states}, our spectral theorems characterize the
  density-excited measure $\nu_p$ and allow eigenstates orthogonal to
  $\rho_p u$. Determining whether the full low-lying many-body excitation
  spectrum in the thermodynamic limit agrees with Bogoliubov's quasiparticle
  Fock space (or ruling out dark excitations below the plasma gap at fixed
  high density) requires control beyond longitudinal density probes.
  \item \emph{Explicit quantitative density threshold and finite temperature.}
  The uniform BEC threshold $D$ in Theorem~\ref{thm:all-box-bec} is
  existential. Obtaining an explicit numerical threshold in $r_s$, extending
  uniform BEC and plasmon concentration to positive temperature below the
  condensation scale (where quantum Monte Carlo estimates of the
  superconducting transition temperature of the three-dimensional Bose
  one-component plasma are available~\cite{ZhangEtAl2023}), and establishing
  analogous condensation and collective response results for the two-component
  charged Bose gas~\cite{LiebSolovej2004} are natural directions for future
  work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 90 comparison targets listed in Table~\ref{tab:lean-map} (encoding the
theorems and key auxiliary lemmas of Sections~\ref{sec:model}--\ref{sec:bec},
together with the algebraic atomic-unit conversion of Remark~\ref{rem:units})
have been formally proved from first principles in Lean~4.36.0 (Mathlib
\code{v4.36.0}, commit \hashcode{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}) using
only Lean's three standard axioms (\code{propext}, \code{Classical.choice}, and
\code{Quot.sound}). The 24-digit numerical enclosures for the depletion
constants are independently verified by rational interval arithmetic
(\code{scripts/constants.py}). The standalone Lean~4 repository is publicly
available at \url{https://github.com/takkyu2/coulomb-bec-lean} and archived on
Zenodo at \url{https://doi.org/10.5281/zenodo.25667912}.

\subsection{Architecture and scope of the formalization}\label{app:arch}

The formalization enforces a strict specification-versus-proof separation:
\begin{itemize}
  \item \code{Challenge.lean} (990 lines, 55,274 bytes, importing only
  \code{Mathlib}) states all 167 public model, observable, and constant
  definitions together with all 90 comparison targets in the \code{CoulombBEC}
  namespace, placing a single intentional \code{by sorry} at each target slot.
  \item \code{Solution.lean} re-exports all 90 proved theorems from 1,373
  proof modules under \code{CoulombBEC/} (1,376 Lean \code{module} files in
  total, 104,149 physical lines, zero unused modules, zero \code{sorry}
  placeholders outside \code{Challenge.lean}, and no import of
  \code{Challenge.lean}).
  \item Eleven internal combinatorial detour and tile modules
  (\hashcode{CoulombBEC/PeriodicDetours.lean} and
  \hashcode{CoulombBEC/Tile*.lean}) adapt periodic-detour and separated-subset
  combinatorics from the companion Apache-2.0 repository
  \hashcode{cubic-bose-hubbard-bec-lean} (\hashcode{BH/ChoicesOfPaths.lean}) to
  inverse-square transverse decay on the periodic continuum grid; all Coulomb
  model definitions, analytical estimates, and all 90 comparison targets are
  developed independently.
\end{itemize}

\subsection{Correspondence with Lean declarations}\label{app:correspondence}

Table~\ref{tab:lean-map} maps the results of this manuscript to all 90 verified
comparison targets in \code{comparator.json} together with their top-level
proof modules in \code{CoulombBEC/}. Several entries collect both theorem
statements and auxiliary lemmas discussed in the surrounding proof text
(notably \code{infrared_depletion}, \code{contact_regular_bound},
\code{Bottom.synth_bound}, \code{Ground.electric}, \code{canonical_position},
and \code{tight_depletion}), while \code{canonical_response} also supplies the
maximal eigenfamily existence stated in Theorem~\ref{thm:ground-structure}(1).

\begin{table}[t]
\centering
\scriptsize
\caption{Complete correspondence between manuscript results (including
auxiliary lemmas discussed in the proof text) and all 90 verified
Lean~4 comparison targets in the \code{CoulombBEC} namespace
(\code{Challenge.lean} and \code{CoulombBEC/*.lean}).}
\label{tab:lean-map}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.35cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{4.35cm}@{}}
\toprule
Manuscript locus & Verified Lean targets in \code{CoulombBEC} & Proof modules in \code{CoulombBEC/} \\
\midrule
Prop.~\ref{prop:coulomb-id}, Rem.~\ref{rem:units} &
\code{green_poisson}, \code{point_heat_limit}, \code{coulomb_identity}, \code{atomic_conversion} &
\code{Model.lean}, \code{Point.lean}, \code{Density.lean}, \code{Units.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:ground-structure} &
\code{ground_exists}, \code{complex_ground_exists}, \code{Eigen.regular}, \code{Ground.bottom}, \code{Ground.stationary}, \code{Ground.even}, \code{Ground.vacuum}, \code{Ground.only_sign}, \code{Ground.rest}, \code{Ground.no_elastic}, \code{ComplexGround.phase}, \code{ComplexGround.q_eq} &
\code{Ground.lean}, \code{ComplexState.lean}, \code{Clipping.lean}, \code{Symmetries.lean}, \code{Rest.lean}, \code{Phase.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:point-eq} &
\code{canonical_point_equation} &
\code{CanonicalEquation.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:fsum-measure} &
\code{canonical_response}, \code{response_invariant}, \code{complex_response_invariant}, \code{one_sided_fsum} &
\code{Spectrum.lean}, \code{Invariant.lean}, \code{ComplexResponse.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:bog-continuum} &
\code{bog_eq}, \code{reference_weighted_summable}, \code{boxSum_limit}, \code{band_error}, \code{joint_band_limit} &
\code{Profile.lean}, \code{Lattice.lean}, \code{Shells.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:bootstrap} &
\code{fSum_second}, \code{third_upper}, \code{deviation_bound}, \code{finite_bec}, \code{subcritical_bec}, \code{spread_pair_bound} &
\code{Moments.lean}, \code{Third.lean}, \code{Bootstrap.lean}, \code{Spread.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:foldy}, eq.~\eqref{eq:window-rate} &
\code{foldy_lower}, \code{foldy_upper}, \code{uniform_static}, \code{spread_rate}, \code{static_and_spread_small}, \code{window_rate}, \code{window_limit}, \code{complex_window_rate}, \code{complex_window_limit} &
\code{FoldyLower.lean}, \code{FoldyUpper.lean}, \code{Bounds.lean}, \code{Concentration.lean}, \code{Window.lean}, \code{ComplexResponse.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:mesoscopic} &
\code{infrared_depletion}, \code{finite_depletion}, \code{finite_distance}, \code{mesoscopic_errors}, \code{mesoscopic_coefficient}, \code{lower_all_boxes}, \code{one_sided_depletion}, \code{coefficient_lower}, \code{occupation_of_depletion}, \code{local_one_body} &
\code{Infrared.lean}, \code{Comparison.lean}, \code{Asymptotics.lean}, \code{Loss.lean}, \code{OneSided.lean}, \code{OneBody.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:hessian} &
\code{Ground.label_bound}, \code{Regular.contact_nonneg}, \code{hessian_formula}, \code{hessian_bounds}, \code{fourth_bound}, \code{contact_regular_bound}, \code{uniform_hessian}, \code{contact_deficit} &
\code{LabelBound.lean}, \code{Contact.lean}, \code{Hessian.lean}, \code{HessianRate.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:residuals} &
\code{Bottom.synth_bound}, \code{Ground.electric}, \code{Ground.acceleration_line}, \code{densityForce_limit}, \code{force_approximation}, \code{spread_residual}, \code{collision_bound}, \code{physical_residual} &
\code{SuperpositionLimit.lean}, \code{Electric.lean}, \code{Acceleration.lean}, \code{DensityForce.lean}, \code{CollisionSource.lean}, \code{PhysicalResidual.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:velocity} &
\code{uniform_velocity} &
\code{CanonicalEquation.lean} \\
\addlinespace[2pt]
Thms.~\ref{thm:bounded-concentration}--\ref{thm:all-mode-rate} &
\code{longitudinal_concentration}, \code{longitudinal_limit}, \code{longitudinal_rate}, \code{relative_concentration} &
\code{UniformResponse.lean}, \code{AllFrequencies.lean} \\
\addlinespace[2pt]
Thm.~\ref{thm:marginals} &
\code{canonical_position}, \code{uniform_marginal}, \code{uniform_crowding}, \code{simultaneous_crowding}, \code{local_square_form}, \code{uniform_annulus} &
\code{PositionStatistics.lean}, \code{StatisticsBounds.lean} \\
\addlinespace[2pt]
Thms.~\ref{thm:shortage}--\ref{thm:confined} &
\code{uniform_shortage}, \code{uniform_field}, \code{canonical_product}, \code{uniform_confined} &
\code{UniformShortage.lean}, \code{UniformField.lean}, \code{CanonicalProduct.lean}, \code{UniformConfined.lean} \\
\addlinespace[2pt]
Thms.~\ref{thm:slab}--\ref{thm:exact-depletion} &
\code{slab_detection}, \code{tight_depletion}, \code{all_box_errors}, \code{depletion_coefficient}, \code{uniform_depletion}, \code{uniform_bec}, \code{high_density_bec}, \code{atomic_depletion} &
\code{Slab.lean}, \code{TightDepletion.lean}, \code{AllBoxDepletion.lean}, \code{AtomicDepletion.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Recorded verification and cryptographic fingerprints}\label{app:records}

On 2026-12-26 UTC, a clean verification ran from an empty project build
directory on an \code{x86_64} Linux host inside a 16-vCPU, 32~GiB cgroup~v2
scope (single-threaded per Lean source via \code{weakLeanArgs = ["-j1"]},
5 Lake workers for compilation). All Lean build, axiom, separate-environment
type/body comparison (comparing all 90 theorem types and all 173 definition
and structure declarations), dual-kernel comparator, and Verso rendering stages passed with zero
proof warnings and zero unauthorized axioms, summarized in
Table~\ref{tab:verify}. On the initial run, the Python constants script
encountered a standard-library module-name collision with
\code{scripts/types.py}; invoking
\code{python3 -I -B -S scripts/constants.py --terms 130 --digits 24}
and running the dual-kernel comparator in a second clean cgroup scope
reproduced \code{docs/constants.out} byte-for-byte and passed all checks.
During standalone packaging, \code{scripts/types.py} was renamed to
\code{scripts/check_types.py} to prevent the collision permanently, and only
the 11 attribution docstring headers in
\code{PeriodicDetours.lean} and \code{Tile*.lean} were updated to public
repository coordinates, leaving every non-comment byte of all 1,376 Lean
files identically preserved (comment-stripped SHA-256
\hashcode{df3bc02977a33f8bd1b6ae95ffe80c71192649906969073b9dd59e65f160ef9e};
\code{Challenge.lean} SHA-256
\hashcode{0a299ccf980838a4141e11d51247bb3c799de1d533d1752344e84e6f6e5e2362}
unchanged). Full logs and reproduction scripts are archived in
\code{docs/Verification.md} of the standalone repository.

\begin{table}[t]
\centering
\scriptsize
\caption{Summary of clean Linux verification and standalone repository
fingerprints for \code{coulomb-bec-lean} (Lean~4.36.0, Mathlib~\code{v4.36.0}).}
\label{tab:verify}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{4.6cm} >{\raggedright\arraybackslash}X@{}}
\toprule
Verification item & Checked outcome / digest \\
\midrule
Clean build (\code{Solution}, \code{Challenge}) &
1,228.69\,s (21,001 Lake jobs; 1,373 \code{CoulombBEC/} modules; 0 proof warnings; cgroup peak 10.17\,GiB; max RSS 3.06\,GiB) \\
Axiom audit (\code{Axioms.lean}) &
2.04\,s; all 90 targets depend exclusively on \code{[propext, Classical.choice, Quot.sound]} \\
Separate-environment type/body check &
7.16\,s; all 263 declarations (90 theorems, 166 definitions, 7 \code{Box} declarations) match identically (SHA-256 \code{18666b02...}) \\
Dual-kernel Lake Comparator (\code{bwrap}) &
219.47\,s (cgroup peak 3.57\,GiB); \code{con-ron --jobs=2 --verified} (Lean \code{v4.37.0-rc2}) accepted 69,554 declarations; Lean default kernel accepted \\
Isolated Verso rendering of \code{Challenge} &
25.30\,s; 3,373,991\,B HTML; all 90 targets rendered, 0 missing \\
Independent rational constants check &
Exact 24-digit enclosures for $\pi$, $J = \int_0^\infty (1 + r^4)^{-1/2}\,\dd r$, $\cdep$, $\kap$, and $\cat = \kap\cdep$ (\code{scripts/constants.py} matches \code{docs/constants.out}) \\
Standalone repository footprint &
1,401 files, 4,410,710\,B (4.21\,MiB); commit \code{36a7f5e}; Zenodo DOI \href{https://doi.org/10.5281/zenodo.25667912}{10.5281/zenodo.25667912}; \code{Inputs SHA256} \code{03051789...}; \code{Lean SHA256} \code{de13879c...} (VM pre-packaging \code{dd100851...}) \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage

{\raggedright

}

\end{document}